\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,enumitem,microtype}
\usepackage{pict2e}
\newtheorem*{beamtransfer}{Corollary}
\usepackage[hidelinks,pdfstartview=FitH,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Rejnaldo Narkaj},pdftitle={Optimal pivot orderings on the complex projective line},
 pdfsubject={Nodal products, displacement thresholds and Gaussian beams}}
\newtheorem{major}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\setlist{leftmargin=1.8em,topsep=4pt,itemsep=3pt,parsep=1pt}
\renewcommand{\arraystretch}{1.12}
\allowdisplaybreaks[2]
\def\Hk{\mathcal H_k}
\def\dd{\,d}
\def\ssq{S^2}
\def\ip#1#2{\langle #1,#2\rangle}
\def\K{\mathcal K}
\def\rf{\mathcal R}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Span}{span}
\newcommand{\HH}{\mathcal P_n}
\newcommand{\Kap}{\kappa_2}

\title[Optimal pivot orderings on the complex projective line]{Optimal pivot orderings on the complex
projective line}
\author{Rejnaldo Narkaj}
\address{Independent Researcher}
\email{rejnaldo@gmail.com}
\date{}
\begin{document}
\begin{abstract}
We ask how large the smallest diagonal entry in a QR factorization can be made by permuting the
normalized evaluation kernels of degree-$(N-1)$ binary forms. For quasi-uniform nodes with comparable
nodal products, moving one node a distance $r$ while preserving separation makes the optimum uniformly
positive at scale $\sqrt{\log N/N}$. The condition number of the Gram matrix remains of order $N$ up
to the larger scale $1/\log N$. We obtain these laws from a weighted sum of nodal products and a
finite-rank formula for inverse interpolation. The sum also gives a distance ordering and sharp
displacement bounds for elliptic Fekete sets. With comparable initial products and moves bounded by a
fixed positive multiple of $N^{-1/2}$, the optimal number of moves has order $(\log\log N)^2$. On the
resulting arrays backward pivoting keeps every pivot bounded below, whereas the last pivot tends to
zero under maximum-residual pivoting and in probability under randomly pivoted Cholesky. On the
two-sphere, reversing the orientation of a single Gaussian beam can restore maximal $L^4$ growth
throughout the ordered basis.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{intro}
Permuting the columns of a square matrix preserves its singular values. It can substantially change
the smallest diagonal entry of its triangular factor. For polynomial interpolation on the projective
line, a single change of node can amplify this difference. There is a range of displacements in which
one ordering keeps every pivot bounded away from zero, another has a vanishing last pivot, and the
Gram condition number stays within a constant factor of its initial value.

\subsection{The full factorization}
Let $n=N-1$. Equip the space $\HH$ of homogeneous binary forms of degree $n$ with the
Bombieri--Weyl inner product, for which $\binom{n}{j}^{1/2}z^{n-j}w^j$, $0\le j\le n$,
form an orthonormal basis. For $N$ distinct nodes $X\subset\mathbb{CP}^1$,
choose unit lifts $s_x$. Write $T_XF=(F(s_x))_{x\in X}$, $Q_X=T_X^*$ and $G_X=T_XT_X^*$. The columns
$q_x$ of $Q_X$ are the unit evaluation kernels. For a permutation $\pi$ with matrix $\Pi$, factor
$Q_X\Pi=U_\Pi R_\Pi$ with $U_\Pi$ unitary and $R_\Pi$ upper triangular with positive diagonal. Then
$R_\Pi^*R_\Pi=\Pi^*G_X\Pi$.

Write $x_j^\pi$ for the node in position $j$ and $P_{j-1}^\pi$ for orthogonal projection onto the span
of the preceding columns. We study
\begin{equation}\label{objective}
 b_j^\pi=(I-P_{j-1}^\pi)q_{x_j^\pi},\quad
 u_j^\pi=b_j^\pi/\|b_j^\pi\|_2,\qquad
 \beta_+(X)=\max_\pi\min_{1\le j\le N}\|b_j^\pi\|_2 .
\end{equation}

Here $\|b_j^\pi\|_2=(R_\Pi)_{jj}$, and the coefficient norm is the Hilbert norm of $\HH$. The last
residual has a special role. Once its node is fixed, its norm is independent of the order of the other
columns. An ordering that realizes the best last pivot could still lose at an earlier step. We shall
construct one that controls all these steps at once.

Two applications explain the minimum over the entire diagonal. In zero-forcing detection
\cite{WFGV,Golden}, the least-norm filter that separates a column from its predecessors has
norm $1/(R_\Pi)_{jj}$ by orthogonal projection. After exact cancellation of the later
columns, with unit signal power and white noise
of unit variance, the output signal-to-noise ratio is $(R_\Pi)_{jj}^2$. The weakest step
therefore determines the objective in \eqref{objective}. In the spherical realization the same
pivot is the absolute inner product of a normalized Gaussian beam with its Gram--Schmidt output.
Keeping every pivot large then controls an entire orthonormal basis.

Identify the projective line with $\ssq$ by the Hopf map. Use probability area $\sigma$, half-chord
distance $d(x,y)=|x-y|/2=|\det(s_x,s_y)|$, spacing $\delta=N^{-1/2}$ and scaled distance
$\rho=d/\delta$. A ball of radius $t\le1$ has measure $t^2$. Angular distance and $d$ are comparable.
We use the word pole for an oriented point of $\ssq$.

The nodal product at $x$ is
\[
 D_x(X)=\prod_{z\in X\setminus\{x\}}d(x,z).
\]
Call an array quasi-uniform if its minimum separation is at least $c\delta$ and its covering radius is
at most $C\delta$ for fixed positive $c,C$. Products are \emph{comparable} if $\max_xD_x/\min_xD_x$
stays bounded. These hypotheses hold for the point sets of Beltr\'an, Etayo, Marzo and Ortega-Cerd\`a
\cite{BEMO}. Section~\ref{sec:exist} specifies their orientation.

\subsection{Moving one node}
We write $\beta_-(X)=\min_\pi\min_j\|b_j^\pi\|_2$. Write $\Kap(G_X)$ for the
ratio of the largest and smallest eigenvalues of $G_X$. For every ordering $\Kap(G_X)=\Kap(R_\Pi)^2$,
where $\Kap(R_\Pi)$ is the ratio of the extreme singular values. Thus the spectrum of the input and
the diagonal of an ordered factor measure different properties.

\begin{major}[Two displacement scales]\label{th:scales}
Let $Z$ be quasi-uniform with comparable products. Replace $h\in Z$ by $a$ with $r=d(h,a)$, obtaining
an array $X$ separated by at least $c_1\delta$. Uniformly in the move,
\begin{align}
 \beta_+(X)&\asymp\min\{1,(1+\sqrt N r)/\sqrt{\log N}\},&
 \beta_-(X)&\asymp\frac{1}{(1+\sqrt N r)\sqrt{\log N}},\label{eq:piv-both}\\
 \Kap(G_X)&\asymp N(1+r^2(\log N)^2).\label{eq:condition}
\end{align}
The constants depend only on the initial geometry, the product ratio and $c_1$. Placing $a$ last gives
a minimum pivot comparable to $\beta_-(X)$.
\end{major}

In particular, the interval
\[
  \sqrt{\log N/N}\ \lesssim r\lesssim\ 1/\log N
\]
consists of scales at which some order has all pivots uniformly positive and $\Kap(G_X)\asymp N$. The
two middle rows of the table mark the ends of this interval. Entries give orders of magnitude for
moves satisfying the separation hypothesis.

\par\smallskip\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Displacement & $\beta_+(X)$ & $\beta_-(X)$ & $\Kap(G_X)$\\
\midrule
$r=0$ & $(\log N)^{-1/2}$ & $(\log N)^{-1/2}$ & $N$\\
$r\asymp\delta\sqrt{\log N}$ & $1$ & $(\log N)^{-1}$ & $N$\\
$r\asymp1/\log N$ & $1$ & $\sqrt{(\log N)/N}$ & $N$\\
$r\asymp1$ & $1$ & $(N\log N)^{-1/2}$ & $N(\log N)^2$\\
\bottomrule
\end{tabular*}
\end{center}\smallskip

Two different features of interpolation account for the two scales. The last pivot is the reciprocal
norm of a single cardinal polynomial. The inverse evaluation map can have a much larger norm because
many cardinal polynomials contribute coherently. Section~\ref{sec:spectral} quantifies this effect
even as a new node approaches a retained one.

\subsection{A criterion from the nodal products}
To select the last node we measure the size of its cardinal polynomial by a weighted sum over the array.

For a quasi-uniform set $X$, abbreviate $D_x=D_x(X)$ and $w_s(x,y)=(1+\rho(x,y))^{-s}$. We allow
products to vary subject to the condition
\begin{equation}\label{variation}
 D_z\le C(1+\rho(x,z))^\nu D_x \qquad(x,z\in X),
\end{equation}
with fixed $\nu\ge0$. Define
\begin{equation}\label{K}
 \K_x=\frac{\sum_{z\in X}w_2(x,z)D_z^2}{D_x^2},
 \qquad \K=\min_{x\in X}\K_x .
\end{equation}
The normalization of chordal distances in $D_x$ cancels in \eqref{K}.

\begin{major}[Optimal minimum residual]\label{general}
For every quasi-uniform array satisfying \eqref{variation},
\[
  1\le\K\lesssim\log N,\qquad
  \beta_+(X)\asymp\K^{-1/2}.
\]
Choose $h$ minimizing $\K_x$ and list the poles in decreasing distance from $h$, breaking ties
arbitrarily. Every residual before the last is bounded below by a fixed positive constant. The last
has norm comparable to $\K^{-1/2}$. For every ordering,
\begin{equation}\label{overlap}
 \sup_{y\in\ssq}|\ip{u_N^\pi}{q_y}|\lesssim\K^{-1/2}.
\end{equation}
\end{major}

The weights decay quadratically, exactly balancing the growth in the number of nodes in successive
dyadic annuli. Comparable products therefore give $\K\asymp\log N$. For elliptic Fekete sets, Etayo
\cite[Theorem 2.11]{Eta} obtains the integral comparison underlying \eqref{K}.
Sections~\ref{sec:local} and~\ref{sec:order} derive it under \eqref{variation} and use the minimizing
node to control every preceding projection. Section~\ref{sec:fek} gives a sharp displacement budget
for Fekete sets in terms of their own $\K$.

\subsection{Finite changes of nodes}
In a product of distances, replacing a few points changes only the corresponding factors.
The next theorem measures their effect after adding the spacing $\delta$ to each distance.
This keeps the quotient finite even at a deleted pole.

\begin{major}[Finitely many moves]\label{finite}
Let $Z$ be quasi-uniform with comparable products. Delete $H\subset Z$ and insert $A$, where
$|A|=|H|=m$ is fixed. Suppose $X=(Z\setminus H)\cup A$ has $N$ points and separation at least
$c_1\delta$. Put
\begin{equation}\label{weight}
 W(y)=\frac{\prod_{a\in A}(\delta+d(y,a))}
               {\prod_{h\in H}(\delta+d(y,h))},\qquad
 T=\max_{y\in\ssq}W(y).
\end{equation}
Then
\begin{equation}\label{finresult}
 \beta_+(X)\asymp\min\{1,T/\sqrt{\log N}\}.
\end{equation}
There is an ordering with all residuals except possibly the last bounded below by a fixed positive
constant, and last residual comparable to $\beta_+(X)$. The constants may depend on the
geometry bounds, the initial product ratio, $c_1$ and $m$.
\end{major}

A single move has $T=1+r/\delta$, which gives the first estimate in Theorem~\ref{th:scales}. For a
fixed number $m$ of freely chosen sources the least possible order of the maximum displacement giving
$\beta_+(X)\gtrsim1$ is $N^{-1/2}(\log N)^{1/(2m)}$ (Corollary~\ref{budget}). The constants here depend
on $m$.

\subsection{Growing budgets and pivot selection}
Suppose $Z$ is quasi-uniform with comparable products. Allow at most $m$ labelled nodes to
move a distance at most $b$ each. For this displacement problem we require final separation
at least $c_1\delta$, where $0<c_1\le c/2$ and $c\delta$ is an initial separation bound.
Call an order successful if all its pivots are bounded below uniformly in $N$. The
quantity that detects failure in the next theorem is the largest final overlap
\[
  \omega(X)=\max_\pi\sup_{y\in\ssq}|\ip{u_N^\pi}{q_y}|.
\]
It dominates $\beta_+(X)$ because the last pivot is the overlap with the last input.

\begin{major}[Sharp count at fixed scaled displacement]\label{main}
For every fixed $B_0>0$, displacements bounded by $B_0\delta$ allow a successful order with
$O_{B_0}((1+\log\log N)^2)$ moves. Under the same displacement bound,
$m=o((1+\log\log N)^2)$ implies $\omega(X)\to0$ uniformly in all admissible arrays.
If $b=o(\delta)$, the same decay holds even when all $N$ nodes may move.
\end{major}

The quantitative form, Theorem~\ref{bounds}, treats variable $b$ and $m$.
An outward displacement in a cap raises the product at the center. Packing limits the
gain obtainable from a given number of changes.

Which orders exploit this gain? The distance rule of Theorem~\ref{general} takes $O(N^2)$
elementary operations. Backward selection by zero-forcing V-BLAST is exactly optimal
(Proposition~\ref{greedy}). Two forward rules behave differently at full rank. Column-pivoted
QR \cite{BG} selects a remaining column of largest residual norm. Randomly pivoted
Cholesky (RP) samples in proportion to the squared residual norms \cite[Algorithm 1]{RP}.
Write $p_i=\|b_i^\pi\|_2$ and $b(\pi)=\min_i p_i$.

\begin{major}[Final residual under forward and randomized pivoting]\label{alg:forward}
Let $Z$ be quasi-uniform with comparable products. Replace $m$ nodes by arbitrary
destinations so that the resulting $N$ nodes are distinct. Uniformly for $0\le m\le N$,
every maximum-residual forward order satisfies
\[
 p_N=b(\pi)\lesssim [1+\log(N/(1+m))]^{-1/2}.
\]
Under RP, outside an event of probability at most $C\exp(-c\sqrt{\log N})$,
\[
 p_N\le C\big((\log N)^{-1/2}+\log(1+m)/\log N\big)^{1/2}.
\]
\end{major}

On the same arrays constructed for Theorem~\ref{main}, every backward choice succeeds,
whereas the last pivot is $O((\log N)^{-1/2})$ for the maximum-residual rule and
$O((\log N)^{-1/4})$ with high probability for RP (Corollary~\ref{jointgap}).
These are full-rank statements. Approximation error at a prescribed lower rank is a
separate question \cite{RP,Stein}.

\subsection{Gaussian beams and conventions}
For $N=2k+1$ a unitary map $\Phi_k\colon\mathcal P_{2k}\to\Hk$ takes an evaluation kernel to
a normalized Gaussian beam in the space of degree-$k$ spherical harmonics on $(\ssq,\sigma)$.
Each prefix of the output must span the same subspace as the corresponding input prefix.
Section~\ref{sec:beams} shows that a single reversal of orientation can restore
$\|\Phi_k u_j^\pi\|_{L^4(\sigma)}\asymp k^{1/8}$ for every $j$ in a suitable order.
Theorem~\ref{parity} treats the parity of several reversals. The polynomial results hold for
either parity of $N$.

All asymptotic statements concern sufficiently large $N$. We write $f\lesssim g$ for
$f\le Cg$ with $C$ independent of $N$ and the varying data, $f\gtrsim g$ for $g\lesssim f$,
and $f\asymp g$ when both bounds hold. Constants may depend on the fixed geometry,
product or variation bounds and any parameters declared fixed. Logarithms are natural
and $\log^+t=\max(0,\log t)$ for $t>0$.

\emph{Organization.} Sections~\ref{sec:spin} and~\ref{sec:order} prove Theorem~\ref{general}.
Section~\ref{sec:moves} proves Theorem~\ref{finite} and treats Fekete sets.
The finite-rank formula in Theorem~\ref{th:finite-rank} leads to Theorem~\ref{th:scales}
in Section~\ref{sec:spectral}. Sections~\ref{sec:grow} and~\ref{sec:construction}
prove Theorem~\ref{main}. Section~\ref{sec:pivots} proves Theorem~\ref{alg:forward}.
Section~\ref{sec:beams} derives the spherical norm estimates and compares triangular
and symmetric orthogonalization.

\section{Cardinal polynomials and the last pivot}\label{sec:spin}
\subsection{Evaluation and distance}
We take inner products linear in their first argument, and denote the coefficient norm of a form by
$\|\cdot\|_{\HH}$. For a unit lift $s$ the evaluation kernel is $K_s(t)=\ip{t}{s}^n$. By the binomial
theorem and the determinant identity,
\begin{equation*}
 \ip{K_t}{K_s}=\ip{s}{t}^n,\qquad
 |\ip{K_t}{K_s}|=(1-|\det(s,t)|^2)^{n/2}.
\end{equation*}
For any $F\in\HH$, evaluation at $s$ is given by $F(s)=\ip{F}{q_s}$ with $q_s=K_s$.
The monomials of Section~\ref{intro} are orthogonal for probability area. Each squared
integral equals $1/N$ by the beta integral with $|z|^2$ uniform on $[0,1]$. Thus
\begin{equation}\label{iso}
 \|F\|_{(2)}^2:=\int_{\ssq}|F|^2\dd\sigma=\|F\|_{\HH}^2/N .
\end{equation}
Moduli are taken on unit lifts. For each pole $x$ choose a unit lift $s_x$ and put
$\ell_x(s)=\det(s,s_x)$. Then $|\ell_x(y)|=d(x,y)$.

Evaluation at any $N$ distinct points is invertible by the root count. Given earlier poles $S$ and a
next pole $x$, Hilbert space duality yields
\begin{equation}\label{extreme}
 \dist(q_x,\Span\{q_z:z\in S\})
 =\max_{\substack{F\ne0,\ \deg F=n\\ F|_S=0}}
        \frac{|F(x)|}{\sqrt N\|F\|_{(2)}} .
\end{equation}
For $P=\prod_{z\in X}\ell_z$ and $P_x=P/\ell_x$, the last output with final pole $x$ is a form of
modulus $|P_x|/(\sqrt N\|P_x\|_{(2)})$. In particular the norm of the last residual is $D_x/(\sqrt
N\|P_x\|_{(2)})$.

\subsection{From nodal products to integral norms}\label{sec:local}
The product $D_z$ is the modulus of the derivative of $P$ at its simple zero $z$ in a centered unitary
chart. We need the corresponding linear estimate throughout the cell of $z$. Rescaling by the point
spacing turns this into a question about separated zeros of a normal family.

For a quasi-uniform array satisfying \eqref{variation} let $z(y)$ be any nearest node and put
$E(y)=D_{z(y)}$. The choice on ties affects estimates only by a bounded factor. For all $y,v$,
\begin{equation}\label{moderate}
 E(y)\lesssim (1+\rho(y,v))^\nu E(v).
\end{equation}
This follows by applying \eqref{variation} to the two nearest nodes and using the covering radius.

\begin{lemma}[Local size of the nodal polynomial]\label{field}
Uniformly on the sphere one has
\begin{equation}\label{fieldbound}
 |P(y)|\asymp d(y,X) E(y).
\end{equation}
\end{lemma}
\begin{proof}
We first show $|P(y)|\lesssim\delta E(y)$. Suppose to the contrary that the supremum $M$ of
$|P(y)|/(\delta E(y))$ tends to infinity along a sequence. Choose $y_0$ with ratio at least $M/2$.
Bounded $N$ are excluded by separation and compactness. Use a unitary spinor chart centered at $y_0$
and form
\[
 g(w)=\frac{P(U(1,\delta w))}{M\delta E(y_0)},\qquad U\in U(2),\quad x(U(1,0))=y_0 .
\]
On each fixed disk $|w|\le R$ the omitted lift normalization is $(1+\delta^2|w|^2)^{N/2}\le
e^{R^2/2}$. Equation \eqref{moderate} therefore bounds $g$ uniformly there. Extract a locally
convergent subsequence. Its limit is nonzero at zero. Covering gives a zero $w_N$ in a fixed disk,
converging along a subsequence to $w_*$. If the corresponding node is $z$, differentiation of its
single vanishing factor gives
\[
 |g'(w_N)|=\frac{D_z}{M E(y_0)}
              (1+\delta^2|w_N|^2)^{(N-2)/2}\longrightarrow0 .
\]
Hence the limit has a zero of multiplicity at least two at $w_*$. Distinct zeros in the chart have
Euclidean separation bounded below since their half-chord distance is at most $\delta |w-w'|$.
Counting zeros on a small circle about $w_*$ by Rouch\'e's theorem gives a contradiction.

Now center the same chart at $z=z(y)$ and divide by $\delta D_z$ instead of $M\delta E(y_0)$. The
upper bound together with \eqref{moderate} gives a normal family. Each member has a zero at zero with
derivative of modulus one. The point $y$ has a coordinate $w_y$ in a fixed disk for large $N$, with
$d(y,z)\asymp\delta |w_y|$. The quotients $g(w)/w$ in this second normalization are locally bounded
and bounded below in modulus at $w_y$, uniformly over the choices. If the lower bound failed, a
subsequence would converge with $w_y\to w_*$ and limit quotient zero there. At $w_*=0$ this
contradicts the derivative normalization. At a nonzero $w_*$ a further zero would approach $w_*$,
contradicting the nearest-node choice of $z$. Restoring the bounded lift normalization proves
\eqref{fieldbound}.
\end{proof}

\begin{lemma}\label{integral}
For $x\in X$,
\begin{align}
 N\|P_x\|_{(2)}^2
 &\asymp \int_{\ssq}\frac{E(y)^2}{(\delta+d(x,y))^2}\dd\sigma(y)
 \asymp \sum_{z\in X}w_2(x,z)D_z^2=D_x^2\K_x,\label{deleted}\\
 |P_x(y)|&\lesssim\frac{D_{z(y)}}{1+\rho(x,z(y))}.\label{card}
\end{align}
More generally, for any nonempty subset $\mathcal I$ of at most a fixed number of nodes,
\begin{equation}\label{removed}
 \left|\frac{P(y)}{\prod_{b\in \mathcal I}\ell_b(y)}\right|
 \lesssim \delta^{1-|\mathcal I|} E(y)\prod_{b\in \mathcal I}w_1(b,y).
\end{equation}
\end{lemma}
\begin{proof}
At most one removed factor can be smaller than a sufficiently small fixed multiple of $\delta$. Its
modulus cancels against $d(y,X)$ in \eqref{fieldbound}. Otherwise use covering. This proves
\eqref{removed}, with values at roots interpreted by continuity, and hence \eqref{card}.

Every Voronoi cell at $z$ is contained in a ball of radius $C\delta$ and contains one of radius
$c\delta$. On it, $1+\rho(x,y)\asymp1+\rho(x,z)$. Integration on cells gives the comparison of the
integral with the sum and the upper bound for the deleted norm. In each inner ball choose an annulus
with radii $c\delta/3$ and $2c\delta/3$. There $|P|\gtrsim\delta D_z$ and
$d(y,x)\lesssim\delta+d(z,x)$. These disjoint annuli give the reverse bound.
\end{proof}

For elliptic Fekete configurations, \eqref{deleted} agrees after rescaling the distances with the
one-point-deleted estimate of Etayo \cite[Theorem 2.11]{Eta}. The use of \eqref{variation} permits
changes of finitely many nodes which need not preserve maximality of the Vandermonde product.

\section{An ordering that controls every pivot}\label{sec:order}
The last pivot tests a polynomial with all but one of its zeros prescribed. At an earlier step the
later nodes are free. We use this freedom to remove factors that would otherwise make the polynomial
too large away from the node being tested.

\subsection{An extra power of decay at the minimizing node}
By separation, the number of nodes in any ball of scaled radius $R$ is $O((1+R)^2)$. Consequently
$\sum_z w_4(x,z)\lesssim1$ and $\sum_z w_2(x,z)\lesssim\log N$ by dyadic summation. Taking $x$ with
maximal $D_x$ proves $\K\lesssim\log N$. The diagonal term gives $\K\ge1$.

\begin{lemma}\label{extra}
If $\K_h\le C_0\K$ then
\begin{equation}\label{extraeq}
 \sum_{z\in X}w_4(h,z)D_z^2\lesssim_{C_0}D_h^2.
\end{equation}
\end{lemma}
\begin{proof}
First note that
\[
 \sum_{x\in X}w_4(h,x)w_2(x,z)\lesssim w_2(h,z).
\]
For $\rho(h,x)\le\rho(h,z)/2$, sum $w_4(h,x)$ and compare the other factor to $w_2(h,z)$. On the
complement, discard $w_2(x,z)$ and sum the tail of $w_4(h,x)$ by packing. Since $\K D_x^2\le\sum_z
w_2(x,z)D_z^2$, multiplying by $w_4(h,x)$ and summing gives
\[
 \K\sum_x w_4(h,x)D_x^2
 \lesssim \sum_z w_2(h,z)D_z^2=\K_h D_h^2.
\]
Divide by $\K$.
\end{proof}

\subsection{Ordering by distance}
\begin{proof}[Proof of Theorem~\ref{general}]
If the last pole is $x$, \eqref{extreme} and \eqref{deleted} show that its residual has norm
comparable to $\K_x^{-1/2}$. For an arbitrary $y$ with nearest node $z$, the triangle inequality gives
\[
 1+\rho(x,v)\le (1+\rho(x,z))(1+\rho(z,v)),
 \qquad
 D_x^2\K_x\ge w_2(x,z)D_z^2\K_z.
\]
Together with \eqref{card} and the normalized last form in Section~\ref{sec:spin}, this gives
\eqref{overlap} and hence the upper bound on $\beta_+$.

For the converse, choose $h$ minimizing $\K_x$ and put the poles in decreasing distance from $h$. For
each $x\ne h$ it suffices by \eqref{extreme} to construct a degree-$N-1$ form $F$ vanishing on all
preceding poles with $\|F\|_{(2)}\lesssim\delta|F(x)|$.

\emph{Near the last pole.} For $d(x,h)\le C_1\delta$, with a large fixed $C_1$, take
\[
 F=\frac{P\,\ell_{-x}}{\ell_x\ell_h}.
\]
It vanishes at every other node except $h$, which is last. Since $|\ell_{-x}(x)|=1$, one has
$|F(x)|=D_x/d(x,h)\asymp D_h/\delta$. On the cell at $z$, \eqref{removed} gives
\[
 |F(y)|\lesssim\delta^{-1}D_z w_2(h,z).
\]
Integration over the cells and Lemma~\ref{extra} give $\|F\|_{(2)}^2\lesssim D_h^2$ as required.

\emph{Far from the last pole.} Choose an integer $s>\nu+1$. There are $s$ distinct later poles
$z_1,\ldots,z_s$ at distance $O_s(\delta)$ from $x$ if $C_1$ is large enough. To see this, let
$C_{\mathrm{cov}}\delta$ bound the covering radius in angular distance. At angular distances $3jC_{\mathrm{cov}}\delta$, $1\le j\le
s$, along a minimizing arc from $x$ towards $h$, choose a node within angular distance $C_{\mathrm{cov}}\delta$ of
each mark. The nodes are different and strictly closer to $h$, since half-chord distance increases
with angle. This also covers ties in the original order. Use
\[
 F=\frac{P\,\ell_{-x}^{\,s}}{\ell_x\prod_{j=1}^s\ell_{z_j}} .
\]
Then $|F(x)|\asymp D_x\delta^{-s}$. All the removed nodes are within bounded scaled distance of $x$.
Equations \eqref{moderate} and \eqref{removed} give
\[
 \frac{|F(y)|}{|F(x)|}\lesssim(1+\rho(x,y))^{\nu-s-1}.
\]
Its square integrates to $O(\delta^2)$. The final pole is $h$, so all the asserted residual bounds
follow.
\end{proof}

\subsection{Computing the geometric order}\label{sec:comp}
For a concrete family the criterion can be evaluated directly from the nodes. Compute $a_x=\sum_{z\ne
x}\log d(x,z)$ and use
\[
  \log\K_x=\log\sum_{z\in X}
     \exp\big(2(a_z-a_x)-2\log(1+\rho(x,z))\big).
\]
Subtracting the largest exponent before summation and adding it back after the logarithm avoids
forming small products. These evaluations require $O(N^2)$ elementary operations including the
logarithms. A sort by distance to a minimizing node gives the order in Theorem~\ref{general}. The
constants in the comparison depend on the geometry of the family. For an individual finite set the
exact maximum in \eqref{objective} can instead be computed using Proposition~\ref{greedy}.

\subsection{An exact ordering rule for arbitrary finite families}
An exact alternative is the zero-forcing V-BLAST rule \cite[Section 3.1 and Appendix]{WFGV}. Its
detection order fills a Gram--Schmidt list backwards. For a column $q_x$ in a set $S$, the vector of
least norm pairing to one with $q_x$ and to zero with the other columns is the orthogonal residual
divided by its squared norm. Its norm is $1/d_S(x)$ in the notation below. For related formulations
see \cite{Golden,Kannan}, the real distance identities in \cite[Sections 2--3]{CP} and the QR
formulation in \cite[Section 2]{PAT}.

\begin{proposition}[Backward selection]\label{greedy}
For linearly independent unit vectors indexed by $X$, define
$d_S(x)=\dist(q_x,\Span\{q_z:z\in S\setminus\{x\}\})$. Then
\[
 \beta_+(X)=\min_{\varnothing\ne S\subseteq X}\ \max_{x\in S}d_S(x).
\]
Starting with $S=X$, choose a maximizer of $d_S$ as the last unfilled position, remove it from $S$ and
repeat. Every choice in a tie is optimal.
\end{proposition}
\begin{proof}
In any given ordering, the last element of $S$ has all others in $S$ among its predecessors. Its
residual is therefore at most $\max_{x\in S}d_S(x)$. Conversely at each backward choice the points
left after removal will be exactly its predecessors. Its eventual residual equals the selected maximum
and is bounded below by the right side.
\end{proof}

The Schur complement gives $d_S(x)^2=1/(G_S^{-1})_{xx}$ for the Gram matrix $G_S$. The subset formula
will let us transfer a lower bound from a single geometric order to every execution of the backward
rule.

\section{Fixed displacements and elliptic Fekete points}\label{sec:moves}
\subsection{How the products change}
Away from the marked nodes, the quotient of the new and old polynomials is a product of distance
ratios in modulus. The shifts by $\delta$ in \eqref{weight} describe what remains of these ratios
within one cell of a zero or a pole.

We first record a transfer principle for \eqref{variation}. Let $Z$ be quasi-uniform with this
property, and form $X$ by the replacements of Theorem~\ref{finite}. Retain the assumption on
separation of $X$. Use subscripts on $P$ and $E$ in this section to indicate the entire set, and write
$P_{Z,x}=P_Z/\ell_x$.

\begin{lemma}[Transfer of nodal products]\label{transfer}
$X$ is quasi-uniform. Its products satisfy \eqref{variation} with exponent $\nu+2m$ and
\begin{equation}\label{envelope}
 E_X(y)\asymp E_Z(y)W(y)
\end{equation}
uniformly in $y$, with no lower bound required on the distances from inserted to deleted nodes.
\end{lemma}
\begin{proof}
Deleting $m$ nodes preserves covering up to a constant depending on $m$. Starting at any point, mark
$m+1$ locations separated by three angular covering radii on a short geodesic and choose nearby
distinct nodes. At least one survives. For large $N$ the arc fits inside an angular semicircle.

For a finite set $B$ put $U_B(y)=\prod_{b\in B}d(y,b)/(\delta+d(y,b))$. Fix a sufficiently small
$\tau>0$ depending on the two separations. At most one node of either full set is within $\tau\delta$
of $y$ in that set. Thus
\[
 d(y,Z)\asymp\delta\,U_H(y)U_{Z\setminus H}^{\,\mathrm{near}}(y),
\]
where the superscript means we keep only factors with $d(y,b)<\tau\delta$. This uses covering and the
fact that the at most $m$ omitted far factors of $U_H$ are bounded below. The same relation holds for
$X$ with $A$ in place of $H$ and precisely the same surviving near factors. Away from the nodes it
follows that
\[
 |P_X(y)|=|P_Z(y)|\,W(y)\,\frac{U_A(y)}{U_H(y)}
       \asymp d(y,X) E_Z(y)W(y)
\]
by Lemma~\ref{field}. Both $W(y)/W(v)$ and its reciprocal are at most $(1+\rho(y,v))^{2m}$ by the
triangle inequality. Divide by $d(y,x)$ and let $y\to x\in X$ to compare $D_x(X)$ with $E_Z(x)W(x)$,
using local comparability \eqref{moderate} even on cell boundaries. Applying this comparison at a
nearest node proves \eqref{envelope} and \eqref{variation} for $X$.
\end{proof}

\subsection{A rational function on the projective line}
If $Z$ has comparable products, the common scale in $E_Z$ cancels. By \eqref{deleted} and
\eqref{envelope} we then have for $x\in X$
\begin{equation}\label{energyW}
 \K_x(X)\asymp\frac{1}{W(x)^2}
  \int_{\ssq}\frac{W(y)^2}{(\delta+d(x,y))^2}\dd\sigma(y).
\end{equation}

The maximum $T$ alone gives a poor bound if inserted directly in the integral. The partial fractions
below separate a bounded background from peaks at the deleted nodes. Each peak has a uniformly bounded
contribution after the appropriate normalization.

\begin{lemma}[Partial fractions]\label{partial}
For the weight \eqref{weight}, assuming only separation of $H$, $T\gtrsim_m1$ and
\begin{equation}\label{polebound}
 W(y)\lesssim 1+T\sum_{h\in H}w_1(h,y).
\end{equation}
If $\delta T$ is sufficiently small, $W(y)\gtrsim1$ outside the union of the $m$ balls of radius
$C_m\delta T$ about $H$, where the constant may also depend on separation.
\end{lemma}
\begin{proof}
The case $m=0$ is immediate. Otherwise take a point $u$ at fixed positive distance from $H\cup A$,
possible by the ball area formula. There $W(u)\asymp_m1$. On the projective line consider the
degree-zero quotient
\begin{equation}\label{rational}
 \rf(s)=\frac{\prod_{a\in A}\ell_a(s)}{\prod_{h\in H}\ell_h(s)}
      =c+\sum_{h\in H}c_h\frac{\ell_{-h}(s)}{\ell_h(s)}.
\end{equation}
The decomposition follows by removing the simple principal part at each $h$. The remaining holomorphic
function on the projective line is constant. Canceled poles have coefficient zero. Since
$|\ell_{-h}(h)|=1$ and the deleted poles are separated,
\begin{equation}\label{coeffs}
 |c_h|=\frac{\prod_a d(h,a)}{\prod_{g\in H\setminus\{h\}}d(h,g)}
   \lesssim \delta W(h)\le\delta T,\qquad
 |c-\rf(u)|\lesssim\delta T.
\end{equation}
In particular $|c|\lesssim1+\delta T$.

For any $y$ choose $v$ within distance $\delta$ of $y$ at distance at least $c_m\delta$ from all
marked points. This follows by the area bound for $2m$ small balls. Then $W(y)\asymp
W(v)\asymp|\rf(v)|$, and $d(h,v)\gtrsim_m\delta+d(h,y)$. The decomposition gives \eqref{polebound},
since $\delta T$ is absorbed by $T w_1(h,y)$ for any one $h$ up to a constant.

If $\delta T$ is small enough, $|\rf(u)|\gtrsim_m1$ gives $|c|\gtrsim1$. At distance at least
$C_m\delta T$ from all poles the sum in \eqref{rational} has modulus at most $|c|/2$ by
\eqref{coeffs}, with $C_m$ large. Increase it so the distances are also at least $\delta$. There
$W(y)\gtrsim|\rf(y)|$, as required.
\end{proof}

\subsection{A lower bound for the weighted sum}
\begin{lemma}\label{obstruct}
Let $Z$ be quasi-uniform and satisfy \eqref{variation}. For any fixed number of moves preserving
separation at scale $\delta$,
\begin{equation}\label{obstruction}
 \K(X)\gtrsim 1+\K(Z)/T^2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $K=\K(Z)$ and abbreviate $D_z=D_z(Z)$. For $v\in Z$ put
\[
 G_v(y)=\frac{E_Z(y)^2}{(\delta+d(v,y))^2},
 \qquad I_v=\int G_v\dd\sigma\asymp D_v^2\K_v(Z)
\]
by \eqref{deleted}. If $z\in Z$ is nearest to $y$, the triangle inequality as in the proof of
Theorem~\ref{general} gives
\[
 \delta^2 G_v(y)\lesssim w_2(v,z)D_z^2
 \le \frac{D_v^2\K_v(Z)}{\K_z(Z)}\lesssim I_v/K.
\]
Thus a region of area $\alpha\delta^2$ carries at most $C\alpha/K$ of the integral, uniformly in $v$.

If $T\ge c_0\sqrt{K}$, use $\K(X)\ge1$. Otherwise $\delta T\to0$, since $K\lesssim\log N$. Outside a
region of area at most $C'\delta^2 T^2$, Lemma~\ref{partial} gives $W\gtrsim1$. Choosing $c_0$ small
enough, at least half of each $I_v$ lies outside that region. For $x\in X$ take a nearest $v\in Z$.
Then $d(v,x)\lesssim\delta$, so Lemma~\ref{transfer} and \eqref{deleted} give
\[
 D_x(X)^2\K_x(X)\asymp\int G_v(y)W(y)^2\dd\sigma(y)
 \gtrsim I_v\gtrsim D_v^2K .
\]
Since $D_x(X)\lesssim D_v T$, this proves \eqref{obstruction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
The integral in \eqref{energyW} is bounded above by $C(\log N+T^2)$ uniformly in $x$. The constant
term of \eqref{polebound} gives $O(\log N)$ by radial integration. Each other term after squaring uses
\[
 \delta^{-2}\int w_2(x,y)w_2(h,y)\dd\sigma(y)\lesssim1
\]
by Cauchy--Schwarz and $\int w_4(x,y)\dd\sigma(y)\lesssim\delta^2$. Since the number of terms is
fixed, their sum gives the required bound. By covering there is an $x\in X$ within $O(\delta)$ of a
maximizer of $W$, hence $W(x)\gtrsim T$. This proves $\K(X)\lesssim1+\log N/T^2$.

For the converse, comparable products on $Z$ give $\K(Z)\asymp\log N$ by radial integration in
\eqref{deleted}. Lemma~\ref{obstruct} proves the reverse inequality. Apply Theorem~\ref{general} to
conclude.
\end{proof}

\subsection{Clusters and the displacement budget}
\begin{corollary}[One move and clustered moves]\label{cluster}
For one move from $h$ to $a$ one has $T=1+d(h,a)/\delta$. More generally, if $H=\{h_1,\ldots,h_m\}$
lies in a ball of radius $C_0\delta$ and $A=\{a_1,\ldots,a_m\}$, then
\[
 T\asymp_{m,C_0}\prod_{i=1}^m(1+d(h_i,a_i)/\delta).
\]
Under the hypotheses of Theorem~\ref{finite}, suppose the clustered sources move by
distances comparable to $r$. Then
\[
  \beta_+(X)\asymp\min\left\{1,\frac{(1+r/\delta)^m}{\sqrt{\log N}}\right\},
  \qquad r_m=\delta(\log N)^{1/(2m)}
\]
with $\beta_+(X)\gtrsim1$ for $r\gtrsim r_m$ and $\beta_+(X)\to0$ for $r=o(r_m)$.
\end{corollary}
\begin{proof}
The triangle inequality bounds each ratio above by $1+d(h_i,a_i)/\delta$. At $y=h_1$ each denominator
is $O_{C_0}(\delta)$, and each numerator is comparable to $\delta+d(h_i,a_i)$. For one move the upper
bound is attained exactly. Substitution into \eqref{finresult} gives the two regimes.
\end{proof}

\begin{corollary}[Least displacement with a fixed budget]\label{budget}
Let $Z$ be quasi-uniform with comparable products. For fixed $m\ge1$, the least possible order of the
largest displacement in a family of at most $m$ moves giving $\beta_+(X)\gtrsim1$ is $r_m$, allowing the
moved poles to be chosen. The final separation constant $c_1$ in Theorem~\ref{finite}
is fixed and sufficiently small for the construction.
\end{corollary}
\begin{proof}
For all displacements at most $b$, the triangle inequality gives $T\le(1+b/\delta)^m$ without any
clustering assumption. If $b/r_m$ tends to zero along a subsequence, \eqref{finresult} gives
$\beta_+(X)\to0$ there.
For sufficiency one can choose $m$ initial nodes in a ball of radius $O_m(\delta)$, then move them to
separated locations at distance comparable to $r_m$. The construction is given in the proof of
Corollary~\ref{weightedbudget} below. Apply Corollary~\ref{cluster}.
\end{proof}

\subsection{Dependence on the relative positions}
\begin{corollary}[Test using only the changed poles]\label{test}
Under the hypotheses of Theorem~\ref{finite} with $m\ge1$, put
\[
  E_{\mathrm{test}}=\max_{h\in H}
   \frac{\prod_{a\in A}d(h,a)}{\prod_{g\in H\setminus\{h\}}d(h,g)} .
\]
Then $T\asymp 1+E_{\mathrm{test}}/\delta$. Thus one can decide the asymptotic threshold using just the distances among
the marked points. The test is independent of the matching of old poles to new ones.
\end{corollary}
\begin{proof}
By \eqref{coeffs}, $E_{\mathrm{test}}=\max_h |c_h|\lesssim\delta T$. Also $T\gtrsim 1$. For the reverse bound take $u$
as in Lemma~\ref{partial}. Evaluating \eqref{rational} at $u$ gives $|c|\lesssim 1+E_{\mathrm{test}}$. For an
arbitrary $y$ take $v$ within $\delta$ of $y$ and at least $c_m\delta$ from all marked points, as in
that proof. Then
\[
 W(y)\lesssim|\rf(v)|\le |c|+\sum_h |c_h|/d(h,v)\lesssim1+E_{\mathrm{test}}/\delta .
\]
This includes shared poles of $H$ and $A$ since their coefficients vanish.
\end{proof}

For example, consider two prescribed moves of equal size $r$ in a family with comparable products. If
the two removed poles are within $O(\delta)$ of one another, the threshold is $\delta(\log N)^{1/4}$.
If their separation is bounded below independently of $N$, at every $y$ at least one ratio defining
$W(y)$ is bounded above by a constant. At $y=h_1$ the first ratio equals $1+r/\delta$ and the second
tends to one when $r=o(1)$. Hence, for these separated sources and $r=o(1)$, $T\asymp1+r/\delta$, and
the threshold is $\delta(\log N)^{1/2}$. The locations of the changes thus affect even the power of
the logarithm.

\subsection{Elliptic Fekete sets}\label{sec:fek}
An elliptic Fekete set $Z$ maximizes $\prod_{i<j}d(z_i,z_j)$ over all $N$ points on $\ssq$. Varying
one point proves
\begin{equation}\label{fek}
 \|P_{Z,x}\|_\infty\le D_x(Z)\qquad(x\in Z).
\end{equation}
This one-point extremal inequality supplies both the geometric hypotheses and the control of the
products needed for Theorem~\ref{general}.

\begin{lemma}[Geometry of Fekete sets]\label{fekgeom}
Suppose $\|P_{Z,x}\|_\infty\le C D_x(Z)$ uniformly. Then $Z$ is quasi-uniform and satisfies
\eqref{variation} with $\nu=1$.
\end{lemma}
\begin{proof}
Put $L_x=P_{Z,x}/P_{Z,x}(s_x)$. Its modulus equals one at $x$ and vanishes at the other nodes. In the
scaled chart of Lemma~\ref{field} centered at $x$ its holomorphic representative is bounded on
$|w|\le2$ by $C e^2$. Cauchy's estimate and the lift factor show $|L_x|\gtrsim1$ for $d(x,y)\le
c\delta$ with $c$ small enough. This gives separation.

For any $y$, interpolate the form $\ip{s}{s_y}^{N-1}$ at the $N$ nodes using $L_x$. Evaluation at $s_y$ gives
\[
 1\le C\sum_{x\in Z}(1-d(x,y)^2)^{(N-1)/2}
 \le C\sum_{x\in Z}e^{-\rho(x,y)^2/4}.
\]
The tail at scaled distances $\ge B$ is uniformly small for large $B$ by packing, which gives
covering. Finally take $u$ at distance $c\delta/2$ from $z\in Z$. By the local lower bound for $|L_z|$
proved above,
\[
 \delta D_z\lesssim |P_Z(u)|\le C d(u,x)D_x
 \lesssim(\delta+d(z,x))D_x .
\]
This proves the product bound.
\end{proof}

\subsection{A weighted displacement law}
\begin{theorem}[Several moves without comparability of products]\label{fekmove}
Let $Z$ be quasi-uniform and satisfy \eqref{variation}, in particular any elliptic Fekete set. Write
$K=\K(Z)$. Replace $h_i$ by $a_i$, $1\le i\le m$, with $m$ fixed, retaining separation at scale
$\delta$. Then
\begin{equation}\label{weightedmove}
 \beta_+(X)\lesssim\min\{1,t/\sqrt K\},\qquad
 t=\prod_{i=1}^{m}\big(1+d(a_i,h_i)/\delta\big).
\end{equation}
The reverse inequality holds up to constants if all $h_i$ are within $C_0\delta$ of a point $h\in Z$
with $\K_h(Z)\le C_0K$. In particular, for one move from a minimizer the bound is sharp for every
admissible destination.
\end{theorem}
\begin{proof}
The triangle inequality gives $T\le t$. Apply Lemma~\ref{obstruct} and Theorem~\ref{general} for the
upper bound. For the reverse inequality, choose $x\in X$ with $d(x,h)\lesssim\delta$ by covering. By
Lemma~\ref{transfer}, $D_x(X)\asymp tD_h(Z)$ since $W(x)\asymp t$ under the cluster assumption. In
addition
\[
 W(y)\le\prod_{i=1}^{m}
  \left(1+\frac{d(a_i,h_i)}{\delta+d(y,h_i)}\right)
 \lesssim 1+t w_1(h,y).
\]
Each nonconstant term in the expansion contains at least one factor $w_1(h_i,y)\lesssim w_1(h,y)$, and
the sum of the coefficients in scaled distances is $t$.

Using \eqref{deleted} for $X$ and integrating on the cells of $Z$ gives
\begin{align*}
 \K_x(X)D_x(X)^2
 &\lesssim\sum_{z\in Z}D_z(Z)^2\{w_2(h,z)+t^2 w_4(h,z)\}\\
 &\lesssim D_h(Z)^2(K+t^2)
\end{align*}
by Lemma~\ref{extra}. Thus $\K(X)\lesssim1+K/t^2$. Theorem~\ref{general} gives the claim.
\end{proof}

\begin{corollary}[Optimal budget on a weighted array]\label{weightedbudget}
Under the hypotheses on $Z$ above, let $\beta_m(b;Z)$ denote the supremum of $\beta_+(X)$ over at most
$m$ changes, of size at most $b$, for fixed $m\ge1$, $0\le b\le1$, requiring separation at least
$c_1\delta$ for a sufficiently small fixed $c_1>0$. Uniformly in $b$, with constants allowed to depend
on $m$,
\begin{equation}\label{cost}
 \beta_m(b;Z)\asymp\min\left\{1,\frac{(1+b/\delta)^m}{\sqrt{\K(Z)}}\right\}.
\end{equation}
If $\K(Z)\to\infty$, the sharp budget scale for $\beta_m(b;Z)\gtrsim1$ is
$\delta\K(Z)^{1/(2m)}$. If $\K(Z)$ is bounded, no change is needed. In particular every
elliptic Fekete array admits uniformly positive pivots after at most $m$ moves of size
$O_m(\delta(\log N)^{1/(2m)})$.
\end{corollary}
\begin{proof}
The upper bound follows from \eqref{weightedmove}. Choose $h$ minimizing $\K_h(Z)$. There are $m$
nodes in a ball of radius $C_m\delta$ about $h$ by covering along an arc. For $b\le 8(C_m+1)\delta$,
leaving the set alone gives the lower bound by Theorem~\ref{general}. Otherwise center a ball of
radius $\delta$ at distance $b/2$ from $h$. Each displacement into the ball is between $b/4$ and
$3b/4$. Packing bounds the number of nodes within $2\delta$ of the center. The union of the disks of
radius $c_1\delta$ around them and any previously placed points has area less than $\delta^2$ for
$c_1$ small enough. Insert $m$ points successively in the ball, avoiding those disks.
Theorem~\ref{fekmove} proves the lower bound.

When $\K(Z)\to\infty$ and $b=o(\delta\K(Z)^{1/(2m)})$, the upper bound tends to zero.
Lemma~\ref{transfer} ensures uniform variation on the final arrays, so
Theorem~\ref{general} also yields $\omega(X)\to0$ uniformly. For Fekete sets apply
Lemma~\ref{fekgeom} and $\K(Z)\lesssim\log N$.
\end{proof}

Etayo \cite[Definition 1.2 and Problems 1.3--1.4]{Eta} asks about uniform logarithmic balance for
elliptic Fekete families. Such balance implies comparable products. In that case $\K_x\asymp\log N$ at
every node, by \eqref{deleted} and radial integration, and the threshold agrees with
Corollary~\ref{cluster}. Corollary~\ref{weightedbudget} retains $\K$ as a measured parameter. It
leaves the existence and universality questions about logarithmic balance undecided. The distinction
between control of one ordered sequence of projections and invertibility of a full sampling operator
is also relevant to the density results of Lev and Ortega-Cerd\`a \cite[Theorems 4--5]{Lev}.

\emph{Intermediate scales.} Fix $0<\alpha<1/2$ and first move a single pole of a comparable-product
array through distance $\asymp\delta(\log N)^\alpha$, preserving separation. Such a destination exists
by the packing argument in Corollary~\ref{weightedbudget}. Denote the resulting set by $Z'$. By
Lemma~\ref{transfer}, the scale near the old pole is larger than the scale at a fixed positive
distance by a factor $\asymp(\log N)^\alpha$. Theorems~\ref{general} and~\ref{finite} give
\[
  \K(Z')\asymp(\log N)^{1-2\alpha}.
\]
Corollary~\ref{weightedbudget} now gives the sharp budget for $m$ further moves from $Z'$ as
$\delta(\log N)^{(1/2-\alpha)/m}$. These examples realize a continuum of logarithmic powers in the weighted law.

\section{The Gram spectrum under finite changes}\label{sec:spectral}
The smallest pivot over all orders is determined by the largest column norm of $T_X^{-1}$. The
condition number involves the full operator norm. We first estimate several singular values of
$T_Z^{-1}$ at once. A change of $m$ rows can then affect at most $m$ of the large singular values
beyond their original scale.

\subsection{Singular values of interpolation}\label{sec:sv}
Throughout this section the original array $Z$ is quasi-uniform with $D_z(Z)\asymp D$ uniformly in
$z$. We now allow the new nodes to approach the retained ones arbitrarily closely, subject to
distinctness. Write $\|\cdot\|$ for the Euclidean operator norm of a matrix. For the original array,
packing in rings of width $\delta$ and the kernel formula in Section~\ref{sec:spin} give
\begin{equation}\label{eq:bessel}
 1\le\|T_Z\|^2=\|G_Z\|\le\max_{x\in Z}\sum_{z\in Z}(1-d(x,z)^2)^{n/2}
 \lesssim \sum_{j\ge0}(1+j)^2 e^{-c j^2}\lesssim1 .
\end{equation}
Only separation is needed in \eqref{eq:bessel}. At the chosen lifts let
$L_z=P_{Z,z}/P_{Z,z}(s_z)=T_Z^{-1}e_z$. Equations \eqref{fieldbound}, \eqref{deleted} and \eqref{iso}
yield
\begin{equation}\label{eq:profile}
 |L_z(y)|\asymp\frac{d(y,Z)}{d(y,z)}\lesssim\frac{\delta}{\delta+d(y,z)}
 \quad(y\ne z),\qquad \|L_z\|_{\HH}^2\asymp \log N.
\end{equation}

For the squared norm, the integral in \eqref{deleted} divided by $D_z^2$ is comparable to $\int_0^1
2s(\delta+s)^{-2}\,ds$. Although each column has norm of order $\sqrt{\log N}$, sums over separated
caps produce much larger vectors. A Cauchy matrix distinguishes the contributions of a fixed number of
caps.

\begin{proposition}[Leading singular values]\label{prop:sv}
Let $s_j$ denote singular values in decreasing order.
For every fixed integer $q\ge1$,
\[
 s_q(T_Z^{-1})\asymp_q\sqrt N.
\]
\end{proposition}
\begin{proof}
\emph{The operator norm.} Packing and \eqref{eq:profile} give $\sup_y\sum_z |L_z(y)|\lesssim\sqrt N$, while $\sup_z\int
|L_z|\,d\sigma\lesssim\delta$ by radial integration. Weighted Cauchy--Schwarz gives
\[
 \Big\|\sum_z c_z L_z\Big\|_{\HH}^2
 \le N\sup_y\sum_z |L_z(y)|\ \sum_z |c_z|^2\int |L_z|\,d\sigma
 \lesssim N\|c\|_2^2 .
\]

\emph{Independent directions.} Fix $2q$ distinct points $u_1,\ldots,u_q,v_1,\ldots,v_q$ in a single
affine chart, with continuous choices of unit lifts. The matrix
\[
 \mathsf A_{ij}=\frac{1}{\det(s_{v_i},s_{u_j})}
\]
is invertible. After row and column scalings it is a Cauchy matrix. A linear combination of $q$ simple
fractions with the prescribed poles that vanishes at the $q$ evaluation points has numerator of degree
at most $q-1$ and hence vanishes identically.

Take disjoint fixed small caps $U_j$ about $u_j$ and $V_i$ about $v_i$. Shrink them so
$1/\det(s_y,s_z)$ differs from $\mathsf A_{ij}$ by at most $s_q(\mathsf A)/(2q)$ on $V_i\times U_j$. Changes of lifts
only multiply evaluation coordinates by phases, so we use the chart lifts. Write $n_j=|Z\cap
U_j|\asymp_q N$. For the lower bound cover a concentric cap of half the radius by $C\delta$-balls
centered in $U_j$. Packing gives the upper bound. Define $q$ data vectors with disjoint supports by
\[
 c^{(j)}_z=\frac{\sqrt N\,P_{Z,z}(s_z)}{D n_j}
       \mathbf 1_{\{z\in U_j\}} .
\]
Here $\|c^{(j)}\|_2^2\asymp N/n_j\asymp_q1$, and the disjoint supports give orthogonality. For
$y\in\bigcup_i V_i$ we have exactly
\[
 (T_Z^{-1}c^{(j)})(y)=
 \frac{\sqrt N\,P_Z(s_y)}{D}\,
 \frac{1}{n_j}\sum_{z\in Z\cap U_j}\frac{1}{\det(s_y,s_z)} .
\]
\emph{A uniform lower bound on one cap.} In each $V_i$ retain the points at distance $\ge\epsilon_q\delta$ from $Z$. Their area is bounded
below since all deleted disks together have area at most $\epsilon_q^2$. Take $\epsilon_q^2$ smaller
than half the least cap area among the $V_i$. On this part the common factor has modulus $\gtrsim_q1$
by Lemma~\ref{field}. For any coefficient vector $b$, one component of $\mathsf A b$ has modulus $\ge
s_q(\mathsf A)\|b\|_2/\sqrt q$. Throughout the corresponding cap the averaged row acts on $b$ with error at
most $s_q(\mathsf A)\sum_j|b_j|/(2q)\le s_q(\mathsf A)\|b\|_2/(2\sqrt q)$. Integrating gives
$\|T_Z^{-1}\sum_j b_jc^{(j)}\|_{\HH}\gtrsim_q\sqrt N\|b\|_2$.
The singular value min--max principle finishes the proof.
\end{proof}
In particular $\Kap(G_Z)=\|T_Z\|^2\|T_Z^{-1}\|^2\asymp N$ by \eqref{eq:bessel}. The bound for general
fixed $q$ will control changes of fixed rank.

\subsection{A reduction to the number of replacements}\label{sec:finite-rank}
After the retained values have been interpolated, only the coefficients attached to the deleted nodes
remain free. The matrix of their evaluations at the new nodes determines the correction. Its two Gram
factors account for the norms on the input and output sides.

Let $H=\{h_1,\ldots,h_m\}$ be deleted, $Z_0=Z\setminus H$ retained and $A=\{a_1,\ldots,a_m\}$ inserted.
Assume only that the new array $X=Z_0\cup A$ has $N$ distinct points. Order data as $(Z_0,H)$ and $(Z_0,A)$,
with identical lifts on $Z_0$. Put
\[
  \mathsf B=(L_z(a_i))_{1\le i\le m,\, z\in Z_0},\qquad \mathsf C=(L_{h_j}(a_i))_{i,j=1}^m,
  \qquad Ue_j=L_{h_j}.
\]
Write $\mathsf V=U^*U$ and $\mathsf S=I_m+\mathsf B\mathsf B^*$, both positive definite.
\begin{theorem}[Spectral effect of a fixed number of replacements]\label{th:finite-rank}
For fixed $m\ge1$, the matrix $\mathsf C$ is invertible and
\begin{equation}\label{matrix}
 \Kap(G_X)\asymp_m N+\big\|\mathsf V^{1/2} \mathsf C^{-1} \mathsf S^{1/2}\big\|^2 .
\end{equation}
If $0<\lambda_1\le\cdots\le\lambda_N$ are the eigenvalues of $G_X$, then $\lambda_{m+j}\asymp_{m,j}
N^{-1}$ for every fixed $j\ge1$. No lower bound on the new separation enters the constants.
\end{theorem}
\begin{proof}
For data $(f,g)$, first interpolate the retained values using the original columns. The missing
coefficients $t$ solve $\mathsf C t=g-\mathsf B f$. The identity
\[
 T_XT_Z^{-1}=\begin{pmatrix} I&0\\ \mathsf B&\mathsf C\end{pmatrix}
\]
gives invertibility of $\mathsf C$ and the exact decomposition
\begin{equation}\label{split}
 T_X^{-1}(f,g)=T_Z^{-1}(f,0)+U \mathsf C^{-1}(g-\mathsf B f).
\end{equation}
The second operator has norm $M=\|\mathsf V^{1/2} \mathsf C^{-1}\mathsf S^{1/2}\|$, since $[-\mathsf B\ \ I][-\mathsf B\ \ I]^*=\mathsf S$ and $U^*U=\mathsf V$. More explicitly, $U\mathsf V^{-1/2}$ is an isometry and $\mathsf S^{-1/2}[-\mathsf B\ \ I]$ has orthonormal rows. The first has norm $\lesssim\sqrt N$ by Proposition~\ref{prop:sv}. Thus $\|T_X^{-1}\|\le M+O(\sqrt N)$ and $M\le \|T_X^{-1}\|+O(\sqrt N)$.

The two terms in \eqref{split} could partly cancel when $M$ has order $\sqrt N$. To bound the norm
from below in this regime we use the singular directions that survive a change of rank at most $m$.

Identifying the two data spaces by the displayed order, the difference $T_X^{-1}-T_Z^{-1}$ is $U$
applied to $\mathsf C^{-1}(g-\mathsf B f)-g$, hence has rank at most $m$. If
$\operatorname{rank}(J_1-J_2)\le m$, the leading $(i+m)$-dimensional right singular subspace of $J_1$ meets
$\ker(J_1-J_2)$ in dimension at least $i$. The min--max principle on this intersection gives
$s_{i+m}(J_1)\le s_i(J_2)$ whenever the indices exist. Applying this comparison in both directions yields,
for fixed $j$ and large $N$,
\[
  s_{2m+j}(T_Z^{-1})\le s_{m+j}(T_X^{-1})\le s_j(T_Z^{-1}).
\]
Both ends are comparable to $\sqrt N$ by Proposition~\ref{prop:sv}. This proves the eigenvalue
assertion since $\lambda_i=s_i(T_X^{-1})^{-2}$. In particular $\|T_X^{-1}\|\gtrsim_m\sqrt N$, so
$\|T_X^{-1}\|\asymp_m\sqrt N+M$. Finally $1\le\|T_X\|^2\le\|T_Z\|^2+m$ by the unit row norms. Using
\eqref{eq:bessel}, the identity $\Kap(G_X)=\|T_X\|^2\|T_X^{-1}\|^2$ proves \eqref{matrix}.
\end{proof}

The block formula \eqref{split} applies to any invertible pair of square evaluation maps with the
stated common rows. The spherical geometry supplies the singular value scale and the bounded norm of
the original map. The reduced matrix in \eqref{matrix} has size $m$ but forming its Gram factors still
requires information from the original array.

\subsection{One replacement and near collisions}\label{sec:collision}
Replace $h\in Z$ by $a$, set $r=d(h,a)$ and put $t=d(a,Z)$. The case $a=h$ is interpreted with
$r/t=1$. We first allow $a$ to approach a retained node arbitrarily closely.

Here $r$ measures the displacement and $t$ records proximity to the original array. The term involving
$r/t$ distinguishes a near collision with a retained node from a return to the deleted one.

\begin{proposition}[Near collisions]\label{prop:collision}
For every $a\notin Z\setminus\{h\}$,
\[
 \Kap(G_X)\asymp N+(\log N)(r/t)^2+Nr^2(\log N)^2,\qquad \beta_-(X)\asymp\frac{1}{(r/t)\sqrt{\log N}}.
\]
\end{proposition}
\begin{proof}
For $a=h$ the spectral estimate follows from Proposition~\ref{prop:sv} and \eqref{eq:bessel}. For the
rest of the spectral calculation suppose $a\ne h$, so $t>0$. By \eqref{eq:profile}, the scalar
$\mathsf V$ is comparable to $\log N$ and $|\mathsf C|=|L_h(a)|\asymp t/r$. We claim
\begin{equation}\label{row}
 \mathsf S=1+\sum_{z\ne h}|L_z(a)|^2\asymp 1+Nt^2\log N .
\end{equation}
Only $O(1)$ nodes have distance at most $\delta$ from $a$, and each contributes $O(1)$ by
\eqref{eq:profile}. In each successive dyadic ring of inner radius $s\ge\delta$, the number of nodes
is $O(Ns^2)$ and the squared value is $O(t^2/s^2)$. This gives the upper bound. For $C_0\delta\le
s\le1/4$ and $C_0$ large enough, the ring contains $\gtrsim Ns^2$ retained nodes. The middle third in
radial distance is covered by balls of radius $C\delta$ with centers in the ring, and discarding one
center costs at most one node. Each contributes $\gtrsim t^2/s^2$. Summing over the rings proves
\eqref{row}. Substitution into \eqref{matrix} gives $N+(\log N)(r/t)^2(1+Nt^2\log N)$ up to constants.

For any invertible evaluation map, the distance of $T_X^*e_x$ to the span of all the others is exactly
$1/\|T_X^{-1}e_x\|_{\HH}$. The vector $T_X^{-1}e_x$ is orthogonal to the other columns and pairs to
one with the $x$-th column. Removing predecessors can only increase the distance, and any chosen
column can be put last. Hence
\begin{equation}\label{eq:worst}
  \beta_-(X)^{-1}=\max_{x\in X}\|T_X^{-1}e_x\|_{\HH}.
\end{equation}
For an order ending in $a$, the last pivot is $d_X(a)$, so $\beta_-(X)\le \min_j\|b_j^\pi\|_2\le
d_X(a)$. In \eqref{split} the new cardinal form for $a$ is $L_h/L_h(a)$, of norm comparable to
$\sqrt{\log N}\,r/t$. At a retained node $z$ the new cardinal form is
\[
 L_z-\frac{L_z(a)}{L_h(a)}L_h .
\]
This has norm at most $C\sqrt{\log N}\,r/t$ since $|L_z(a)|\lesssim1$ and $r/t\ge1$. For $a=h$ these
formulas reduce to the original cardinal forms. In either case
$d_X(a)\asymp \beta_-(X)\asymp (\sqrt{\log N}\,r/t)^{-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:scales}]
For one move $T=1+r/\delta$ in \eqref{finresult}. This gives $\beta_+$. Separation of $X$ gives
$t\ge\min\{r,c_1\delta\}$, while covering by $Z$ gives $t\le\min\{r,C\delta\}$. Hence
$r/t\asymp1+\sqrt N r$, including our convention at zero. Proposition~\ref{prop:collision} gives the
assertion about $\beta_-$ and the last position. Finally
\[
  (\log N)(r/t)^2\lesssim(\log N)(1+Nr^2)\lesssim N+Nr^2(\log N)^2,
\]
which proves \eqref{eq:condition}.
\end{proof}

\section{Lower bounds on the number of moves}\label{sec:grow}
The fixed-budget law \eqref{cost} allows the constants to depend on $m$. Two constraints become
visible when $m$ grows. Packing limits the total change of the logarithmic potential, and very short
displacements leave an annulus on which the original logarithmic loss persists.

We use the admissible changes of Theorem~\ref{main} with $1\le m\le N$ and $0\le b\le1$,
allowing zero moves. The supremum of $\beta_+(X)$ over the resulting arrays is denoted by
$\beta_m(b;Z)$ as in Corollary~\ref{weightedbudget}. We abbreviate the ordered vectors
by $u_j$ and write $P_Y=\prod_{z\in Y}\ell_z$, $P_{Y,x}=P_Y/\ell_x$ and $D_z=D_z(Z)$.
Unless stated otherwise, $Z$ is quasi-uniform with comparable products.

\subsection{Uniform results}
Put $B=b/\delta$, $L=1+\log\log(eN)$, and
\[
 J(B)=1+\log^+\!\min\{\sqrt N,1/B\},\qquad J(0)=1+\tfrac12\log N .
\]
Unless indicated otherwise, constants depend only on the fixed geometry and product bounds. They are
independent of $N$, $m$, $b$ and the allowed destinations, for $1\le m\le N$ and $0\le b\le1$.
For a prescribed $B_0>0$ the success constants may depend on $B_0$.

\begin{theorem}[Uniform residual estimates]\label{bounds}
In the comparable case,
\begin{equation}\label{bound}
 \beta_m(b;Z)\lesssim
 \min\left\{J(B)^{-1/2},
 \frac{(1+C B/\sqrt m)^m}{\sqrt{\log N}}\right\}.
\end{equation}
The same bound holds for the absolute overlap of the final unit output with \emph{any} unit evaluation
kernel, for every order and all admissible moves. If
\begin{equation}\label{enough}
 \min(B,1)\sqrt m\ge C_* L ,
\end{equation}
then $\beta_m(b;Z)\asymp J(B)^{-1/2}$. The construction bounds every preterminal residual below by a
uniform positive constant.
\end{theorem}

For later use suppose $\omega(X)\ge\varepsilon$ for a fixed $\varepsilon>0$. We claim that
\begin{equation}\label{necessary}
 b\gtrsim_{\varepsilon}\delta\max\left\{1,\sqrt m\left((\log N)^{1/(2m)}-1\right)\right\}.
\end{equation}
The overlap estimate in \eqref{bound} gives $J(B)\le (C/\varepsilon)^2$ and $B\gtrsim_\varepsilon1$. Put $t=\tfrac12\log\log
N$ and $d_0=\log(C/\varepsilon)\ge0$. For $t\ge2d_0$,
\[
 \frac{CB}{\sqrt m}\ge e^{(t-d_0)/m}-1
 \ge \tfrac12 e^{-d_0}(e^{t/m}-1).
\]
For the last inequality use $1-e^{-(t-d_0)/m}\ge(1-e^{-t/m})/2$. This gives \eqref{necessary}. For
fixed $m$ compare Corollary~\ref{weightedbudget}.

\emph{Why the fixed-budget formula cannot be extrapolated.} Take $m=\lceil L\rceil$, $b=\delta$. The
expression $(1+B)^m/\sqrt{\log N}$ tends to infinity, whereas the upper bound in \eqref{bound} tends
to zero since $B\sqrt m=O(\sqrt L)$. A fixed-$m$ estimate cannot be used with unchanged constants
here. In the opposite regime $m\ge C_*^2 L^2$ the natural spacing is optimal in order of magnitude.

\subsection{A weighted initial array}
Suppose instead that the initial products satisfy \eqref{variation} with exponent $\nu$. For this part
of the proof we abbreviate $\K_z(Z),\K(Z)$ in \eqref{K} to $K_z,K$.
We have $1\le K\lesssim\log N$ by packing at a largest product. In the comparable case $K\asymp\log N$
by covering and radial integration.
\begin{theorem}[Weighted count]\label{weighted}
For quasi-uniform $Z$ satisfying \eqref{variation}, the overlap and residual bound given by the second
entry of \eqref{bound} holds with $\log N$ replaced by $K$. For every fixed $B_0>0$ one can succeed
with displacements at most $B_0\delta$ and at most
\[
 C_{B_0}(1+\log K)^2
\]
moves. If $K\to\infty$, a count $o((\log K)^2)$ at this displacement budget forces uniform decay of
every final overlap. This applies to every elliptic Fekete array.
\end{theorem}
For Fekete arrays the one-point extremal inequality gives \eqref{variation} and quasi-uniformity by
Lemma~\ref{fekgeom}. We do not assume that $K\asymp\log N$ there. The necessity of a nonvanishing
scaled displacement in Theorem~\ref{main} is stated only for comparable products.

\subsection{Truncated distances}
For the initial array write $E(y)=D_v$ at a nearest node $v$ as in
Section~\ref{sec:local}. The estimates below apply under \eqref{variation}.

Choose $\tau>0$ smaller than one tenth of both separation constants and replace every modulus $d(y,v)$
in a product by $d_*(y,v)=\max(d(y,v),\tau\delta)$. Denote the resulting nonnegative function by a
superscript $*$. For $Y=Z$ or $X$ and $x\in Y$,
\begin{equation}\label{trunc}
 \|(P_{Y,x})^*\|_{(2)}\asymp\|P_{Y,x}\|_{(2)} .
\end{equation}
Around a retained zero with distance $s<\tau\delta$, the ratio of the two squared integrands is
$(\tau\delta/s)^2$. In the centered stereographic coordinate $w$ the unnormalized polynomial is $w
g(w)$, with $g$ holomorphic, and $s=|w|/\sqrt{1+|w|^2}$. Both the area density and the lift factor
$(1+|w|^2)^{-(N-1)}$ are comparable to constants throughout the disk. The circular squared mean of $g$
is nondecreasing. Thus the integral of the truncated product squared on the disk is controlled by the
original on its outer half in radius. The disks are disjoint.

From \eqref{fieldbound}, including the case where the nearest factor is truncated,
\[
 (P_{Z,z})^*(y)\asymp E(y)/(1+\rho(y,z)).
\]
If $v$ is nearest to $y$, then $D_z^2K_z\ge w_2(z,v)D_v^2 K_v$ by the triangle inequality. Hence, by \eqref{deleted},
\begin{equation}\label{max}
 \|(P_{Z,z})^*\|_\infty^2\lesssim N\|P_{Z,z}\|_{(2)}^2/K .
\end{equation}
This holds uniformly in $z$.

\begin{lemma}[Cost per moved point]\label{count}
For all $m$ and $b$, every final overlap is at most
$C(1+C'B/\sqrt m)^m/\sqrt K$.
\end{lemma}
\begin{proof}
Match the final point $x$ to its source $z$. Compare the two truncated deleted products pointwise.
When the remaining moved sources are sorted by distance to $y$, their $j$th truncated distance is at
least $c'\delta\sqrt j$ by packing. The same holds for the targets. Thus the ratio and its reciprocal
are at most
\[
 A=\prod_{j=1}^m(1+C B/\sqrt j)\le (1+C'B/\sqrt m)^m
\]
by concavity of the logarithm and $\sum j^{-1/2}\le2\sqrt m$. For $B\le1$, using both directions in
\eqref{trunc} and \eqref{max} gives a factor $A^2$ which can be absorbed by enlarging $C'$.

For $B>1$ retain just $A$ in the numerator. Outside the union of balls of radius $4mb$ about the moved
sources, the truncated product at the targets is at least $(1-1/(4m))^m$ times the original. By
\eqref{max}, the exceptional mass fraction of the original truncated product is at most $C m^3 B^2/K$.
If this is at most $1/2$, \eqref{trunc} gives the required lower bound on the new norm. Otherwise
$\sqrt K\lesssim m^{3/2}B$. Now $(1+C'B/\sqrt m)^m\gtrsim m^{3/2}B$ by the cubic term for $m\ge3$ and
the linear term for $m\le2$. The unit overlap bound suffices.
\end{proof}

\subsection{An obstruction independent of the number of moves}
\begin{lemma}\label{floor}
For comparable initial products every final overlap is $O(J(B)^{-1/2})$, even when all $N$ labels may move.
\end{lemma}
\begin{proof}
It suffices to treat $0\le B\le 1/16$. Match the last point $x$ to $z$ and write $F=P_{X,x}$,
$G=P_{Z,z}$. Take $y_0$ where $|F|$ is largest, put $t=d(y_0,z)$, $D=\max D_v$, and let
$\gamma_0=\log(F^*/G^*)(y_0)$. Thus
\begin{equation}\label{M}
 M=\|F\|_\infty\lesssim e^{\gamma_0} D\,\delta/(\delta+t).
\end{equation}
For $4\delta\le s\le1/8$ let brackets denote probability averages on the annulus $s\le d(y,y_0)\le2s$. First,
\[
 \langle\log |G|\rangle\ge\log(D\delta/(2s+t))-C .
\]
Here \eqref{fieldbound} applies, and the fraction where $d(y,Z)<u\delta$ is $O(u^2)$ for $0<u<1$ by
packing in the enlarged ball. Integrating this tail bounds the mean negative logarithm.

For a point at distance $v$ from $y_0$, the circular mean of its log distance at radius $s'$ is
\[
 f_{s'}(v)=\log\max\{v\sqrt{1-s'^2},\,s'\sqrt{1-v^2}\}.
\]
This follows by averaging the logarithm of the determinant of two unit lifts, using the circle mean of
$\log|a-be^{i\theta}|$. For a source with $v>3s$ and its target, the difference of these means for
$s'\in[s,2s]$ agrees exactly with its contribution to $\gamma_0$. For $v\le3s$, the function $f_{s'}$ is
$O(1/s)$-Lipschitz up to $3s+b$. There are $O((s/\delta)^2)$ such sources. Their total change in means
is $O(Bs/\delta)$. Their contribution to $\gamma_0$ is likewise $O(Bs/\delta)$ in absolute value, by summing
$b$ divided by the smaller of the two truncated distances using packing for both sets. Thus
\[
 \langle\log |F|\rangle\ge
 \log(D\delta/(2s+t))+\gamma_0-C(1+Bs/\delta).
\]
When $Bs\le\delta$, Jensen's inequality, \eqref{M} and the area $3s^2$ give
\[
 N\int_{\mathrm{annulus}} |F|^2\,d\sigma
 \gtrsim M^2(s/\delta)^2\left(\frac{\delta+t}{2s+t}\right)^2
 \gtrsim M^2 .
\]
There are $\gtrsim J(B)$ disjoint dyadic annuli when $J(B)$ is large. For bounded $J(B)$ use the unit
overlap bound.
\end{proof}

\section{A construction at the spacing scale}\label{sec:construction}
At fixed scaled displacement the required gain in the logarithm of the product is of order $\log K$. A
cap of scaled radius $R$ contains $O(R^2)$ nodes. The radial construction below produces a gain of
order $aR$ at its center using displacements of order $a\delta$. This explains the square in the move
count. We must also control the change in the potential between pairs of points to keep the preceding
pivots large.

\subsection{A radial change in the logarithmic potential}
Fix $h\in Z$ minimizing $K_h$. Use the centered scaled stereographic chart $\zeta$ in which $h=0$ and
\[
 d(y,z)=\delta\frac{|\zeta_y-\zeta_z|}
 {\sqrt{1+\delta^2|\zeta_y|^2}\sqrt{1+\delta^2|\zeta_z|^2}} .
\]
Write $r_y=|\zeta_y|$ (infinity at the antipode). Take $2\le R\le N^{1/6}$ and $0<a\le a_0$ for a
sufficiently small fixed $a_0$. Define
\[
 U(y)=a(R-r_y)_+,\qquad
 A_Y(y)=\delta^{-1}P_Y^*(y),\qquad \Delta(y)=\log(A_X(y)/A_Z(y)).
\]
For the original array $A_Z\asymp E$. At any node of the final array $A_X(x)=\tau D_x(X)$ exactly.

\begin{lemma}[Cell displacements]\label{radial}
There is a perturbation fixing $h$, supported on $r_z\le R+C$, with $O(R^2)$ moves of size $\le C
a\delta$. It keeps separation $\ge c\delta/2$ and bounded scaled covering radius. Uniformly for
$y,y'$,
\begin{equation}\label{osc}
 |(\Delta-U)(y)-(\Delta-U)(y')|
 \le C a\log(2+\min\{\rho(y,y'),R\}).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Choosing the displacements.} Partition the planar disk $|v|\le R$ into cells $V_z$ by a nearest node in scaled chart coordinates.
Every point has a node within bounded Euclidean distance by covering and the chart formula, since
$R\le N^{1/6}$. The cells thus have bounded diameter and area and the used sites are uniformly
separated. For each such site put
\[
 p_z=\frac{a}{2\pi}\int_{V_z} v/|v|\,d^2v,\qquad
 \zeta'_z=\zeta_z+p_z,
\]
except that $p_h$ is reset to zero. Here $d^2v$ is planar area. We have $|p_z|\le C a$. The geometric
assertions follow by choosing $a_0$ small.

\emph{The continuous potential.} The continuous first variation at $w=\zeta_y$ is
\begin{equation}\label{flow}
 \frac{a}{2\pi}\int_{|v|\le R}\nabla_v\log|w-v|\cdot
                 \frac{v}{|v|}\,d^2v=a(R-|w|)_+.
\end{equation}
To evaluate the integral, observe that the angular average of $\log|w-te^{i\theta}|$ is
$\log\max(|w|,t)$, whose derivative is $1/t$ for $t>|w|$ and zero below. The singularity of the
gradient is locally integrable.

\emph{The error on a cell.} Subtract from $\Delta$ the position-independent sum of the log ratios of the source and target lift
denominators. For a cell with $s=|w-\zeta_z|$ larger than a fixed constant the remaining term is
\[
 \log|w-\zeta_z-p_z|-\log|w-\zeta_z|.
\]
There is no truncation there by the chart formula, also when $|w|>2R+O(1)$. For $z\ne h$ its
difference from the cell integral in \eqref{flow} is $O(a/s^2)$ by Taylor expansion and the diameter
bound. The gradient in $w$ of the difference is $O(a/s^3)$ by the same argument with one derivative.
The single reset cell contributes $O(a)$ to the error at every point. Nearby cells cost $O(a)$ each by
the Lipschitz bound for the clipped logarithm and local integrability in \eqref{flow}. Their count is
bounded.

\emph{Differences of errors.} Summing absolute errors costs $O(a\log(2+R))$ by packing, including at the point at infinity. For
$\ell=|w-w'|\le R$ with both points within $5R$ of zero, sum absolute errors out to distance $C(1+\ell)$
from either point. This costs $O(a\log(2+\ell))$. Beyond this use $O(a\ell/s^3)$ and sum to get $O(a)$. Here
$\ell\asymp\rho(y,y')$. The absolute estimate covers $\ell>R$ there. When both points lie outside $3R$ the
absolute errors are $O(a)$ each for $R$ large. If one lies inside $3R$ and the other outside $5R$,
$\rho(y,y')\gtrsim R$ by radial distance to $h$. For bounded $R$ the absolute error is $O(a)$, which also gives \eqref{osc}.
\end{proof}

It follows, writing $q=\rho(x,y)$, that
\begin{align}
 A_X(y)/A_X(x)&\lesssim (2+q)^{\nu+C a} e^{U(y)-U(x)},\label{comparison}\\
 A_X(y)/A_X(h)&\lesssim \frac{E(y)}{D_h}
 (2+\min(r_y,R))^{C a} e^{-a\min(r_y,R)}.\label{radialbound}
\end{align}
The last two factors in \eqref{radialbound} together are uniformly bounded. They are $O(e^{-aR/2})$
for $r_y\ge R$, since $C\log(2+s)-s/2$ is bounded above. These estimates allow exponential changes in
the nodal products over many spacings.

\subsection{Interpolation in the perturbed cap}
The order is decreasing distance to $h$. For an input $x$ with $r_x>3R$ the predecessors are
unmodified and the original order applies, taking $R$ larger than a fixed constant. Inside the cap we
must compensate the exponential factor in \eqref{comparison}. The following construction uses later
points distributed on a circle with a nonconstant angular density.

A uniform circle has constant logarithmic potential in its interior. Introducing the first cosine mode
produces a linear term there. This is the term that offsets the inward growth of the perturbed
product.

\begin{lemma}[Later points on a circle]\label{ring}
For a uniformly separated, uniformly covering array $X$ at scale $\delta$, take $x\in X$ with $r=r_x$
sufficiently large and $r\le3R$. There are $n_0\asymp r$ distinct strictly later points $z_j$ such
that
\begin{equation}\label{ringbound}
 \sum_{j=1}^{n_0}\log\frac{d_*(y,z_j)}{d(x,z_j)}
 \ge c_2(r-r_y)_+-C_2\log(2+\rho(x,y)).
\end{equation}
For any fixed integer $l$, $l$ additional strictly later points at bounded scaled distance from $x$
can be reserved disjointly.
\end{lemma}
\begin{proof}
\emph{Choosing later sites.} Rotate the chart so $\zeta_x=r$. Let $H_0$ bound the covering distance in chart coordinates on $|w|\le
4R+O(1)$. Choose a large fixed $D_0>4H_0$ and $t=r-D_0$. Divide the circle of radius $t$ into
$n_0=\lfloor\lambda r\rfloor$ arcs of equal mass for the probability density
\[
 (1+\eta\cos\theta)\frac{d\theta}{2\pi},\qquad \eta=1/2.
\]
Use the angular midpoints and select one point of $X$ within $H_0$ of each midpoint. For fixed
$\lambda>0$ small enough, their mutual midpoint distances exceed $4H_0$ for all large $r$. Each chosen
point is strictly later. To reserve extra points, use disjoint covering balls along the inward radius
starting at distance $D_0+4H_0$ from $x$, spaced by $4H_0$ (increase $H_0$ to at least one). Increase the
lower bound on $r$ depending on $l$. The constants in \eqref{ringbound} do not depend on $l$.

\emph{The first angular mode.} The continuous planar log potential of the circle with this density is, for $w=se^{i\phi}$,
\[
 V(w)=\log\max(t,s)-\tfrac{\eta}{2}\min(s/t,t/s)\cos\phi,
\]
with zero second term at the origin. This follows by the first Fourier coefficient of the logarithm,
with the integrable boundary value obtained by continuity. If $s\le t$, then
\[
 V(w)-V(r)\ge -\log(r/t)+\tfrac{\eta}2(t/r-s/t)
 \ge \tfrac{\eta}{2r}(r-s)-O(D_0/r).
\]
For $t\le s\le r$ the difference is at least $-O(D_0/r)$. For $s\ge r$ it is at least $\log(s/r)$. The
exact chordal correction to the difference is
$-\tfrac12\log((1+\delta^2s^2)/(1+\delta^2r^2))$. For $s\le r$ it is nonnegative, and for $s\ge r$ use
monotonicity of $s/\sqrt{1+\delta^2s^2}$. Multiplication by $n_0$ gives the desired linear term with a
bounded loss.

\emph{Discretizing the circle.} In the difference between evaluations at $y$ and $x$, the normalization
of a site cancels before clipping. To make the cancellation explicit, set
$c(w)=\sqrt{1+\delta^2|w|^2}$, denote the selected coordinates by $v_j$ and write $\mu_j$ for the
normalized measure on arc $j$. After removing the site factor, the errors to be differenced are
\[
 e_j(w)=\log\max\{|w-v_j|,\tau c(w)c(v_j)\}
         -\int\log|w-v|\,d\mu_j(v).
\]
At distance $u$ from the midpoint larger than twice the bounded arc diameter plus $2H_0+2$, the site
error relative to its normalized arc average is $O(1/u)$ and its gradient in the evaluation coordinate
is $O(1/u^2)$. At bounded distance the clipped value and the arc average, after subtraction of the
common scale $\log\delta$, differ by $O(1)$. This uses the positive lower bound on the clipped
distance in scaled units, the bounded arc density per length after multiplying by $n_0$, and
integrability of $|\log |v||$ on a line segment. At $x$ the distance is already above the cutoff.

A disk of radius $u$ meets $O(1+u)$ midpoints, by the arc length bound for a circle inside a disk. For
$s\le 3r$ put $\ell=|w-r|\asymp\rho(x,y)$. Summing errors out to $C(1+\ell)$ about either point costs
$O(\log(2+\ell))$ by dyadic summation. Beyond that radius the difference costs $O(\ell/u^2)$ per site, for a
bounded total. For $s>3r$ the errors at $w$ sum to $O(1)$ and those at $r$ to $O(\log(2+r))$, while
$\rho(x,y)\gtrsim r$. The limiting case $s=\infty$ follows by continuity. This proves
\eqref{ringbound}.
\end{proof}

\begin{proposition}[All earlier projections]\label{pre}
For $a_0$ sufficiently small in Lemma~\ref{radial}, the order just specified gives $\|b_j\|_2\gtrsim1$
for every $j<N$, uniformly in $a,R$.
\end{proposition}
\begin{proof}
For current pole $x$ and any set $S$ of later nodes, put
\[
 F=P_{X,x}\ell_{-x}^{|S|}/\prod_{z\in S}\ell_z.
\]
It is a degree $N-1$ form vanishing on all predecessors. Directly bounding the retained factors by
clipped distances gives
\begin{equation}\label{witness}
 \frac{|F(y)|}{|F(x)|}\le
 \frac{\tau\delta}{d_*(y,x)}\frac{A_X(y)}{A_X(x)}
 \prod_{z\in S}\frac{d(x,z)}{d_*(y,z)} .
\end{equation}
In particular the bound has no constant raised to $|S|$.

For $r_x$ large and at most $3R$ use the circle of Lemma~\ref{ring} and the $l$ extra points. Their
respective contributions are at most
\[
 (2+\rho(x,y))^{C_2}e^{-c_2(r_x-r_y)_+}
 \quad\text{and}\quad C_l(1+\rho(x,y))^{-l}.
\]
Take $a_0<c_2$ and $l>\nu+C a_0+C_2+2$, with $C$ from \eqref{comparison}. Since $U(y)-U(x)\le
a(r_x-r_y)_+$, the quotient in \eqref{witness} is $O((1+\rho(x,y))^{-2})$. Its square integrates to
$O(\delta^2)$.

For bounded $R$ we may enlarge the bounded-radius cutoff to include $3R$ and all moved radii. When
$r_x$ is bounded and $x\ne h$, use $S=\{h\}$. By \eqref{comparison} in both directions $A_X(x)\asymp
A_X(h)$. Equations \eqref{radialbound} and \eqref{witness} bound the quotient by $Cw_2(h,y)E(y)/D_h$.
The squared integral is $O(\delta^2)$ by integration over the cells of $Z$ and \eqref{extraeq}. Apply
\eqref{extreme}. The outside region was covered at the start of this section. All auxiliary points
used inside are strictly later, so ties do not affect the conclusion.
\end{proof}

\subsection{The last pivot and the choice of parameters}
For the last pole $h$, apply \eqref{witness} with $S$ empty and \eqref{radialbound}. Since $h$ is
fixed, $P_{X,h}$ is the final test and equality holds in \eqref{extreme}. We obtain
\begin{align}
 \|b_N\|_2^{-2}\lesssim {}&
  \int_0^R \frac{s(2+s)^{2\nu+C a}}{(1+s)^2}e^{-2as}\,ds
       + e^{-aR} K .\label{finish}
\end{align}
Here the chart density on $s\le R$ is at most $C\delta^2s\,ds$ after angular integration and
$E(y)\lesssim D_h(1+s)^\nu$. Outside, the two last factors of \eqref{radialbound} give $O(e^{-aR/2})$.
Integration of $w_2(h,y)E(y)^2$ over all cells of $Z$ gives $O(\delta^2 D_h^2K)$.

\begin{proof}[Proof of Theorem~\ref{weighted}]
Take $a>0$ fixed and small enough for Lemma~\ref{radial}, Proposition~\ref{pre} and $Ca\le B_0$.
Choose $R=C'(1+\log K)/a$ for a sufficiently large fixed $C'$. It fits the chart since $K\lesssim\log
N$. The integral in \eqref{finish} is bounded with constants depending on $a,\nu$. The second term is
bounded as well. The move count and success follow from Lemma~\ref{radial} and Proposition~\ref{pre}.
For necessity use Lemma~\ref{count} and
\[
 m\log(1+C B_0/\sqrt m)\le C B_0\sqrt m=o(\log K).
\]
Thus every final overlap tends to zero.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{bounds} and~\ref{main}]
The upper bound follows from Lemmas~\ref{count} and~\ref{floor}. For the lower bound assume
\eqref{enough}. If $B\le N^{-1/8}$, keeping $Z$ unchanged gives $\beta_+(Z)\asymp(\log N)^{-1/2}\asymp
J(B)^{-1/2}$ with the distance order of Theorem~\ref{general} on $Z$. Otherwise take $a=c'\min(B,1)$
for a small fixed $c'>0$ and $R=C'L/a$. This is $\le N^{1/6}$ for large $N$. The construction uses at
most $m$ moves by \eqref{enough} with $C_*$ large. For $\nu=0$, the integral in \eqref{finish} is
$O(1+\log(1/a))$. The factor $(2+s)^{Ca}e^{-as}$ is uniformly bounded, and the remaining exponential
controls the tail beyond $1/a$. Also $e^{-aR}K=O(1)$. Now use Proposition~\ref{pre}. Since
$K\asymp\log N$ here, Theorem~\ref{weighted} gives the count at fixed scaled displacement.
Lemma~\ref{floor} covers $b=o(\delta)$ even when every node may move.
\end{proof}

The upper estimate in \eqref{bound} holds for every order, while the construction gives a matching
lower estimate under \eqref{enough}. Determining the least sufficient displacement throughout $1\ll
m\ll(\log\log N)^2$ remains open here.

\section{Forward and backward pivoting at full rank}\label{sec:pivots}
We prove Theorem~\ref{alg:forward}. Only the initial array $Z$ must be quasi-uniform
with comparable products. The final nodes must be distinct, with no quantitative
separation required. Write $u_i=u_i^\pi$ and let $d_X$ be as in Proposition~\ref{greedy}.
The probability rule here samples from the front. Pelleg, Avron and Toledo
\cite[Sections 5--6]{PAT} use random projections to choose from the back.

\subsection{A local obstruction to isolated samples}
Both forward estimates use the same local fact. A normalized form with a large value at one old node
must be detectable at another nearby old node. In a greedy order this forces a drop in a later pivot.
In the randomized order it restricts the possible locations of a large last pivot.

For a unit form $F\in\HH$ we have $N\int |F|^2\,d\sigma=1$ by \eqref{iso}.
A quotient of two forms of the same degree is meromorphic on the sphere.
For the original cardinal forms $L_z$, \eqref{eq:profile} implies, for $R\ge1$,
\begin{equation}\label{alg:profile}
 \sup_{y\in\ssq}\sum_{\substack{z\in Z\\\rho(y,z)\le 2R}}|L_z(y)|\lesssim R.
\end{equation}
Packing gives $O(1)$ sites in the unit ball and $O(s^2)$ in each dyadic ring $s<\rho(y,z)\le 2s$,
$s\ge1$. Each ring contributes $O(s)$ by \eqref{eq:profile}.
\begin{lemma}[Local interpolation bound]\label{alg:local}
For $x\in Z$, $4\le R\le \sqrt N/8$, and $F$ as above, put
\[
 M=\max\{|F(z)|:z\in Z,\ 0<\rho(x,z)\le R\}
\]
with value zero for an empty set. Uniformly in $R$,
\begin{equation}\label{alg:localbound}
 |F(x)|\sqrt{\log R}\ \le\ C_0(1+R^2M).
\end{equation}
\end{lemma}
\begin{proof}
Let $\Omega=\{y\in\ssq:\rho(x,y)\le R\}$ be the closed cap of radius $R\delta$ about $x$. Subtract the interpolant
\[
 F_0=F-\sum_{z\in (Z\cap \Omega)\setminus\{x\}}F(z)L_z .
\]
For $y\in \Omega$, every $z\in Z\cap \Omega$ has $\rho(y,z)\le 2R$. Thus the sum of the cardinal moduli here is
$O(R)$ by \eqref{alg:profile}. The area of $\Omega$ is $R^2/N$. Thus
\[
 \left(N\int_\Omega |F_0|^2\,d\sigma\right)^{1/2}\le 1+CR^2M .
\]
The quotient $F_0/L_x$ is holomorphic inside $\Omega$, including at all the canceled simple zeros. Assume
$F(x)\ne0$. At each radius $\delta\le r<R\delta$ take the circular mean in angle around $x$. In a
centered stereographic coordinate the circles are centered Euclidean circles. The mean log modulus of
the quotient is therefore at least $\log|F(x)|$.

We justify the lower bound on the other factor. For $0<s\le1$ the angular fraction with
$d(y,Z)<s\delta$ is $O(s)$. Only $O(r/\delta)$ sites can contribute, by disjoint small caps in a band
of area $O(r\delta)$. Each contributes a fraction $O(s\delta/r)$ since the Euclidean circle radius is
$2r\sqrt{1-r^2}$. Integrating the tail in $s=e^{-t}$ gives $\langle\log(d(y,Z)/\delta)\rangle\ge-C$.
Hence by \eqref{eq:profile} and Jensen,
\[
 \langle |F_0|^2\rangle\gtrsim |F(x)|^2\delta^2/r^2 .
\]
Integration against $2Nr\,dr$ proves \eqref{alg:localbound}.
\end{proof}

\subsection{Deterministic maximum residual}
For a forward order, orthogonality and the maximizing property at step $i$ imply, whenever $i<j$,
\begin{equation}\label{alg:drop}
 p_j^2+\sum_{\ell=i}^{j-1}|\langle u_\ell,q_{x_j}\rangle|^2
 =\dist(q_{x_j},\Span\{q_{x_s}:s<i\})^2\le p_i^2 .
\end{equation}
This inequality is independent of the tie rule. Let $H$ be the deleted set, and use infinite distance
to $H$ if it is empty.

Suppose $p_N>2C_0/\sqrt{\log R}$. Every $p_i$ exceeds the same threshold. If $x_i$ is a surviving old
node with $\rho(x_i,H)>R$, apply Lemma~\ref{alg:local} to $F(y)=\langle u_i,q_y\rangle$. Its modulus
at $x_i$ is $p_i$. Some other original site $z$ within scaled distance $R$ has $|F(z)|> R^{-2}$. It
survives and cannot precede $x_i$ by orthogonality. Thus $z=x_j$ for $j>i$, and \eqref{alg:drop} gives
\[
 p_j^2\le p_i^2-R^{-4}.
\]
Repeating this step for $\lceil R^4\rceil$ transitions is impossible since $p_i^2\le1$ and the pivots
are positive. Each transition travels at most $R$ in scaled distance.

Put $Q_0=N/(m+1)$. For large $Q_0$ take $R=Q_0^{1/12}$. There is an original site farther than $R(\lceil
R^4\rceil+2)$ from all deletions in the scaled metric. The number of sites excluded by these balls is
at most $CmR^{10}$, whose ratio to $N$ is $O(Q_0^{-1/6})$. Starting there would force the entire
sequence of strict drops in squared pivot size. Thus $p_N\le 2C_0/\sqrt{\log R}$. Bounded $Q_0$ follows
by $p_N\le1$. This proves the first assertion of Theorem~\ref{alg:forward}.

\subsection{Random pivoting}
Fix a label $x$. Given any history with $s$ sites left including $x$, its squared
residual is at least $d_X(x)^2$, while the sum of all remaining squared residuals is at
most $s$. Thus the conditional probability of choosing $x$ is at least $d_X(x)^2/s$.

Multiplying the conditional bounds for survival and using $1-u\le e^{-u}$ gives
\[
  \mathbb P(x\text{ is last})\le
  \exp\left(-d_X(x)^2\sum_{s=2}^N \frac1s\right).
\]
For a surviving original $x$ with $\rho(x,H)>R$, use its unit residual against all other sites. In
\eqref{alg:localbound} we now have $M=0$, so $d_X(x)\le C_0/\sqrt{\log R}$. At most $Cm(1+R)^2$ labels
are exceptional, including all insertions. For large $N$ choose $s_0=\sqrt{\log N}$,
$R=\exp(\sqrt{\log N})$ and $t=A\sqrt{(s_0+\log(1+m))/\log N}$. For $A>C_0$ the nonexceptional labels
satisfy $d_X(x)\le t$. At the last step $p_N=d_X(x)$ for the chosen label $x$. Summing the survival
probabilities over the remaining exceptional labels gives, for large $N$,
\[
 \mathbb P(p_N>t)\le C(1+m)\exp(2s_0-t^2\log N/2)
 \le C\exp(-c s_0)
\]
for a sufficiently large fixed choice of $A$ depending only on the geometry and product bounds. This
completes the proof of Theorem~\ref{alg:forward}. In particular the bound is $O((\log N)^{-1/4})$ for
$\log(1+m)=O(\sqrt{\log N})$. The argument uses the conditional selection probabilities at successive
steps.

\subsection{Separation on the same arrays}
\begin{corollary}[Separation at the sharp move count]\label{jointgap}
For every fixed $B_0>0$ and every quasi-uniform initial array with comparable products as in
Theorem~\ref{main}, there are separated arrays obtained by $O_{B_0}((1+\log\log N)^2)$ moves of size
at most $B_0\delta$ with the following simultaneous properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The backward rule has all pivots bounded below uniformly, for every choice in a tie.
\item Every maximum-residual forward order has $p_N\lesssim(\log N)^{-1/2}$.
\item RP has $p_N\lesssim(\log N)^{-1/4}$ outside an event of probability $O(\exp(-c\sqrt{\log N}))$.
\end{enumerate}
\end{corollary}
\begin{proof}
Use the construction in Theorem~\ref{bounds}, taking $m=\lceil C_*^2 L^2/\min(1,B_0)^2\rceil$. Then
$J(B_0)=O_{B_0}(1)$ and Proposition~\ref{greedy} gives the first assertion by optimality. For the
actual number $m_{\mathrm{act}}\le m$ of replacements, $\log(1+m_{\mathrm{act}})=O_{B_0}(\log L)$ and
$\log(N/(1+m_{\mathrm{act}}))\sim\log N$. The two bounds in Theorem~\ref{alg:forward} therefore give
(ii) and (iii).
\end{proof}

\subsection{A finite example}
In Figure~\ref{fig:one} we use $N=513$, $\varphi=(1+\sqrt5)/2$ and
\[
 t_j=(j+1/2)/N,\qquad
 s_j=(\sqrt{1-t_j},e^{2\pi i j/\varphi}\sqrt{t_j}),\qquad 0\le j<N .
\]
For each $r$ replace $s_0=(z,w)$ by $\sqrt{1-r^2}s_0+re^{i\theta}(-\bar w,\bar z)$.
Of the $128$ equally spaced directions starting at $\theta=0$ we take the first maximizing
the distance to the nearest retained node. Thus the direction can vary with $r$.

\begin{figure}[!htb]
\centering
\setlength{\unitlength}{1pt}
\footnotesize
\begin{picture}(430,128)
\linethickness{0.45pt}\polyline(24.00,105.00)(24.00,24.00)(195.00,24.00)
\linethickness{0.45pt}\polyline(24.00,24.00)(24.00,21.00)
\put(24.00,13.00){\makebox(0,0)[]{0}}
\linethickness{0.45pt}\polyline(66.75,24.00)(66.75,21.00)
\put(66.75,13.00){\makebox(0,0)[]{0.2}}
\linethickness{0.45pt}\polyline(109.50,24.00)(109.50,21.00)
\put(109.50,13.00){\makebox(0,0)[]{0.4}}
\linethickness{0.45pt}\polyline(152.25,24.00)(152.25,21.00)
\put(152.25,13.00){\makebox(0,0)[]{0.6}}
\linethickness{0.45pt}\polyline(195.00,24.00)(195.00,21.00)
\put(195.00,13.00){\makebox(0,0)[]{0.8}}
\put(109.50,3.00){\makebox(0,0)[]{$r$}}
\linethickness{0.45pt}\polyline(21.00,24.00)(24.00,24.00)
\put(18.00,24.00){\makebox(0,0)[r]{0}}
\linethickness{0.45pt}\polyline(21.00,44.25)(24.00,44.25)
\put(18.00,44.25){\makebox(0,0)[r]{0.2}}
\linethickness{0.45pt}\polyline(21.00,64.50)(24.00,64.50)
\put(18.00,64.50){\makebox(0,0)[r]{0.4}}
\linethickness{0.45pt}\polyline(21.00,84.75)(24.00,84.75)
\put(18.00,84.75){\makebox(0,0)[r]{0.6}}
\linethickness{0.45pt}\polyline(21.00,105.00)(24.00,105.00)
\put(18.00,105.00){\makebox(0,0)[r]{0.8}}
\put(109.50,119.00){\makebox(0,0)[]{\textbf{Extreme minimum pivots}}}
\linethickness{0.55pt}\polyline(24.00,92.56)(28.27,96.15)(32.55,98.40)(36.83,99.38)(41.10,101.95)(45.38,103.57)(50.72,98.63)(58.20,98.33)(66.75,99.79)(77.44,101.23)(92.40,97.46)(109.50,100.71)(130.88,102.47)(158.66,96.69)(195.00,96.65)
\put(24.00,92.56){\circle*{2.8}}
\put(28.27,96.15){\circle*{2.8}}
\put(32.55,98.40){\circle*{2.8}}
\put(36.83,99.38){\circle*{2.8}}
\put(41.10,101.95){\circle*{2.8}}
\put(45.38,103.57){\circle*{2.8}}
\put(50.72,98.63){\circle*{2.8}}
\put(58.20,98.33){\circle*{2.8}}
\put(66.75,99.79){\circle*{2.8}}
\put(77.44,101.23){\circle*{2.8}}
\put(92.40,97.46){\circle*{2.8}}
\put(109.50,100.71){\circle*{2.8}}
\put(130.88,102.47){\circle*{2.8}}
\put(158.66,96.69){\circle*{2.8}}
\put(195.00,96.65){\circle*{2.8}}
\linethickness{0.55pt}\polyline(24.00,84.04)(28.27,79.15)(32.55,69.09)(36.83,66.32)(41.10,58.03)(45.38,50.12)(50.72,41.24)(58.20,36.18)(66.75,33.55)(77.44,31.63)(92.40,30.37)(109.50,28.75)(130.88,27.85)(158.66,27.17)(195.00,26.46)
\put(24.00,84.04){\circle{2.8}}
\put(28.27,79.15){\circle{2.8}}
\put(32.55,69.09){\circle{2.8}}
\put(36.83,66.32){\circle{2.8}}
\put(41.10,58.03){\circle{2.8}}
\put(45.38,50.12){\circle{2.8}}
\put(50.72,41.24){\circle{2.8}}
\put(58.20,36.18){\circle{2.8}}
\put(66.75,33.55){\circle{2.8}}
\put(77.44,31.63){\circle{2.8}}
\put(92.40,30.37){\circle{2.8}}
\put(109.50,28.75){\circle{2.8}}
\put(130.88,27.85){\circle{2.8}}
\put(158.66,27.17){\circle{2.8}}
\put(195.00,26.46){\circle{2.8}}
\put(152.00,83.00){\makebox(0,0)[]{$\beta_+$}}
\put(152.00,42.00){\makebox(0,0)[]{$\beta_-$}}
\linethickness{0.45pt}\polyline(248.00,105.00)(248.00,24.00)(419.00,24.00)
\linethickness{0.45pt}\polyline(248.00,24.00)(248.00,21.00)
\put(248.00,13.00){\makebox(0,0)[]{0}}
\linethickness{0.45pt}\polyline(290.75,24.00)(290.75,21.00)
\put(290.75,13.00){\makebox(0,0)[]{0.2}}
\linethickness{0.45pt}\polyline(333.50,24.00)(333.50,21.00)
\put(333.50,13.00){\makebox(0,0)[]{0.4}}
\linethickness{0.45pt}\polyline(376.25,24.00)(376.25,21.00)
\put(376.25,13.00){\makebox(0,0)[]{0.6}}
\linethickness{0.45pt}\polyline(419.00,24.00)(419.00,21.00)
\put(419.00,13.00){\makebox(0,0)[]{0.8}}
\put(333.50,3.00){\makebox(0,0)[]{$r$}}
\linethickness{0.45pt}\polyline(245.00,24.00)(248.00,24.00)
\put(242.00,24.00){\makebox(0,0)[r]{1}}
\linethickness{0.45pt}\polyline(245.00,43.32)(248.00,43.32)
\put(242.00,43.32){\makebox(0,0)[r]{3}}
\linethickness{0.45pt}\polyline(245.00,64.50)(248.00,64.50)
\put(242.00,64.50){\makebox(0,0)[r]{10}}
\linethickness{0.45pt}\polyline(245.00,83.82)(248.00,83.82)
\put(242.00,83.82){\makebox(0,0)[r]{30}}
\linethickness{0.45pt}\polyline(245.00,105.00)(248.00,105.00)
\put(242.00,105.00){\makebox(0,0)[r]{100}}
\put(333.50,119.00){\makebox(0,0)[]{\textbf{Relative condition number}}}
\linethickness{0.55pt}\polyline(248.00,24.00)(252.28,24.50)(256.55,26.04)(260.82,27.33)(265.10,29.06)(269.38,31.85)(274.72,35.71)(282.20,43.49)(290.75,49.68)(301.44,56.53)(316.40,62.54)(333.50,72.34)(354.88,79.61)(382.66,86.64)(419.00,95.55)
\put(248.00,24.00){\circle*{2.8}}
\put(252.28,24.50){\circle*{2.8}}
\put(256.55,26.04){\circle*{2.8}}
\put(260.82,27.33){\circle*{2.8}}
\put(265.10,29.06){\circle*{2.8}}
\put(269.38,31.85){\circle*{2.8}}
\put(274.72,35.71){\circle*{2.8}}
\put(282.20,43.49){\circle*{2.8}}
\put(290.75,49.68){\circle*{2.8}}
\put(301.44,56.53){\circle*{2.8}}
\put(316.40,62.54){\circle*{2.8}}
\put(333.50,72.34){\circle*{2.8}}
\put(354.88,79.61){\circle*{2.8}}
\put(382.66,86.64){\circle*{2.8}}
\put(419.00,95.55){\circle*{2.8}}
\end{picture}
\caption{One move at $N=513$. Best and worst minimum pivots (left)
and $\kappa_2(G_X)/\kappa_2(G_Z)$ on a log scale (right).}\label{fig:one}
\end{figure}

We used double precision and recomputed Cholesky factors in the selected orders.
Proposition~\ref{greedy} gives $\beta_+$ and \eqref{eq:worst} gives $\beta_-$.
At $r=0.8$ the backward minimum was $0.718$, while a maximum-residual order had
last pivot $0.044$. The median last pivot over $64$ RP runs was $0.045$
(PCG64, seed $351$). Ties were resolved by increasing original index.
These observations concern only this finite array.

\section{Ordered Gaussian beams on the two-sphere}\label{sec:beams}
Sogge and Zelditch \cite[Section 6]{SZ} asked how many separated beams can retain large $L^4$ norms
under Gram--Schmidt. Han \cite[pp.~5--6]{Han} reports a positive-density construction of Bourgain. For
unrestricted bases, Han \cite[Theorems 1.2--1.3]{Han2} treats the two exponent ranges separately, and
the online proof \cite{DavisSat} gives a single basis for both ranges on every sphere of dimension at
least two.

For prescribed beams the order matters even when the underlying great circles are fixed. We first
relate coherent overlaps to norm growth, then show that conjugating a single input can change the
outcome of triangular orthogonalization for an entire basis.

\subsection{The spherical realization}
For $n=2k$ take $s=(z,w)$ of unit norm and put
\[
  \eta(s)=(z^2-w^2,i(z^2+w^2),2zw),\qquad
  g_s(\xi)=c_k(\overline{\eta(s)}\cdot\xi)^k .
\]
Here $c_k>0$ normalizes the beam $g_s$ in $L^2(\sigma)$. The
bilinear equalities $\eta\cdot\eta=0$ and $\eta\cdot\bar\eta=2$ give orthonormal real axes for
$\bar\eta$. The oriented normal $x(s)$ identifies the projective line with the sphere. Direct
expansion gives the Hopf coordinates up to an orthogonal change of axes and
\[
 d(x(s),x(t))=|\det(s,t)|,\qquad
 \eta(s)\cdot\overline{\eta(t)}=2\ip{s}{t}^2 .
\]
Polarizing $\int(a\cdot\xi)^{2k}\dd\sigma=C_k(a\cdot a)^k$ on the two null vectors gives
$\ip{g_t}{g_s}=\ip{s}{t}^{2k}$, with constant fixed by $s=t$. The kernels span
$\mathcal P_{2k}$. Equality of Gram matrices therefore defines an isometry, which is
onto by equality of dimensions,
\[
 \Phi_k\colon\mathcal P_{2k}\longrightarrow\Hk,\qquad
 \Phi_k q_s=g_s,\qquad
 \ip{\Phi_k F}{g_s}_{L^2(\sigma)}=\ip{F}{q_s}_{\mathcal P_{2k}}=F(s).
\]
For a pole $x$ write $g_x=g_{s_x}$. The function on the left as the pole varies
is the coherent transform of $\Phi_k F$. Its squared integral is $\|F\|_{\HH}^2/N$
by \eqref{iso}, whereas the harmonic $\Phi_k F$ has squared integral $\|F\|_{\HH}^2$.
Rotating the tangent frame multiplies the beam by a phase. Reversing the pole
conjugates the beam up to phase.

The integral of the absolute value of the unnormalized beam to the power $p'$ is
$\tfrac12\int_{-1}^1(1-t^2)^{kp'/2}\dd t\asymp_{p'} k^{-1/2}$. After normalization, H\"older duality
and the spectral cluster bound of Sogge \cite{Sogge} give for every unit $u\in\Hk$,
\begin{equation}\label{duality}
 k^{1/4-1/(2p)}|\ip{u}{g_x}|
 \lesssim_p\|u\|_p\lesssim_p k^{1/4-1/(2p)}
 \quad(2<p\le6).
\end{equation}
The modulus of the overlap of a normalized output with its input is its residual norm. For the
converse implication we need small overlap with \emph{all} beams.

\subsection{Vanishing overlaps and concentration in tubes}
An inner product with a beam tests a single angular mode along its equator. To control a whole tube we
rotate the equator and separate the finitely many modes nearest the top weight from the remaining
modes. The former are controlled by coherent overlaps, the latter by an energy estimate in latitude.

\begin{lemma}[From overlaps to tube mass]\label{tube}
If $u_k\in\Hk$ are unit vectors and $\epsilon_k=\sup_x|\ip{u_k}{g_x}|\to0$, then
$\|u_k\|_p=o(k^{1/4-1/(2p)})$ for each $2<p<6$.
\end{lemma}
\begin{proof}
Choose an arbitrary polar axis and expand $u_k=\sum_{m=-k}^k c_mY_k^m$ in orthonormal azimuthal modes.
The corresponding forms are the binomially normalized monomials up to phases and interchange of poles.
In fact rotations about the axis act by opposite half angles on the two spinor coordinates, giving the
distinct weights $k-j$ up to sign. Rotation of the physical function preserves the supremum of its
overlaps. For fixed $j=k-|m|$, Cauchy's coefficient bound on $|w/z|=n^{-1/2}$, or on the reciprocal
chart at the other end, gives
\[
 |c_m|\le\epsilon_k(1+n^{-1})^{n/2} n^{j/2}\binom nj^{-1/2}
 \lesssim_j\epsilon_k.
\]

For all $j$, the equatorial strip $|t|\le k^{-1/2}$ in the height coordinate has squared mass at most
$C/\sqrt{j+1}$ for $Y_k^m$. To prove it, write $Y_k^m=e^{im\varphi}f(t)$, so $\int_{-1}^1|f|^2\dd t=2$
and
\[
 (pf')'+Q f=0,\qquad p=1-t^2,\qquad Q=k(k+1)-m^2/p.
\]
Let $A=k(j+1)$ and $s=c\sqrt{(j+1)/k}$ with small fixed $c>0$. On $|t|\le2s$ we have $p\asymp1$,
$Q\asymp A$ and $|p'|+|Q'|/A\lesssim s^{-1}$ by $k(k+1)-m^2=k+j(2k-j)$. Test the equation against
$\chi^2\bar f$, where $\chi=1$ on $[-s,s]$, is supported on $[-2s,2s]$ and $|\chi'|\lesssim 1/s$.
Integrating by parts and absorbing half the derivative term gives
\[
 \int_{-s}^s E(t)\dd t\lesssim A+s^{-2}\lesssim A,\qquad E=p|f'|^2+Q|f|^2.
\]
Since $E'=-p'|f'|^2+Q'|f|^2$, one has $|E'|\lesssim E/s$. Comparing to its mean gives $E\lesssim A/s$,
hence $|f|^2\lesssim1/s$ on $[-s,s]$. This proves the strip bound when $s\ge k^{-1/2}$. For the
remaining bounded values of $j$, normalization suffices.

Longitude orthogonality bounds the squared mass in any such strip by $C_J\epsilon_k^2+C/\sqrt{J+1}$
after splitting at $j=J$. Let $k\to\infty$ and then $J\to\infty$. A tube of width
$(\sqrt{k(k+1)})^{-1/2}$ about a unit geodesic segment lies in the corresponding strip. Sogge's
Corollary 1.2 in \cite{KN} gives the claim at $p=4$. For a real-valued formulation, apply it to the
real and imaginary parts after normalization on subsequences where their norms stay bounded below.
Parts with vanishing norm are controlled by \eqref{duality}. Interpolation with $L^2$ and the $L^6$
bound in \eqref{duality} finishes the proof.
\end{proof}
The conclusion is uniform over any collection for which the overlap bound tends uniformly to zero, by
choosing a violating subsequence otherwise.

\subsection{Consequences for full bases}\label{sec:transfer}
Write $v_j^\pi=\Phi_k u_j^\pi$. We use the following two conclusions, with $p$ fixed,
\begin{align}
  &\|v_j^\pi\|_{L^p(\sigma)}\asymp_p k^{1/4-1/(2p)}
    \quad\text{uniformly in }j,\qquad 2<p\le6,\label{sat}\\
  &\max_\pi\|v_N^\pi\|_{L^p(\sigma)}=o(k^{1/4-1/(2p)}),
    \qquad 2<p<6.\label{loss}
\end{align}
The first refers to a specified ordering. The second concerns every ordering.

\begin{beamtransfer}[Orders and displacement budgets]
Throughout let $N=2k+1$. The hypotheses and fixed constants in each assertion
are those of the cited result.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In Theorem~\ref{general}, bounded $\K$ gives \eqref{sat} for the distance order,
and $\K\to\infty$ gives \eqref{loss}.
\item In Theorem~\ref{finite}, $T\gtrsim\sqrt{\log N}$ gives \eqref{sat} for the order
constructed there, and $T=o(\sqrt{\log N})$ gives \eqref{loss}. For the clustered
moves of Corollary~\ref{cluster} these conditions are $r\gtrsim r_m$ and $r=o(r_m)$,
respectively.
\item The scale in Corollary~\ref{budget} is also sharp for attaining
$\min_j\|v_j^\pi\|_{L^4(\sigma)}\gtrsim k^{1/8}$ in some order.
Under Corollary~\ref{weightedbudget}, if $\K(Z)\to\infty$, the sharp scale for
\eqref{sat} is $\delta\K(Z)^{1/(2m)}$. Bounded $\K(Z)$ requires no changes.
In particular $O_m(\delta(\log N)^{1/(2m)})$ suffices for elliptic Fekete arrays.
\item Both obstructions of Theorem~\ref{main} and the vanishing-overlap regime
of Theorem~\ref{weighted} give \eqref{loss}. Every backward order in
Corollary~\ref{jointgap} gives \eqref{sat}.
\end{enumerate}
\end{beamtransfer}
\begin{proof}
A uniform lower bound for all pivots gives \eqref{sat} by \eqref{duality} because
$|\ip{v_j^\pi}{g_{x_j^\pi}}|=\|b_j^\pi\|_2$. The lower constant depends on this
bound. If $\omega(X)\to0$, Lemma~\ref{tube} gives \eqref{loss}. These two
implications prove (i) by \eqref{overlap} and prove (iv) directly.

For (ii), Lemma~\ref{transfer} gives uniform variation on $X$ for fixed $m$.
By Theorems~\ref{general} and~\ref{finite}, $T=o(\sqrt{\log N})$ then forces
$\K(X)\to\infty$, and the regime $T\gtrsim\sqrt{\log N}$ gives uniformly positive pivots.
Corollary~\ref{cluster} evaluates $T$. For (iii), below the indicated scales by
a factor tending to zero, Corollary~\ref{weightedbudget} gives $\omega(X)\to0$
uniformly. In the comparable case $\K(Z)\asymp\log N$. Passing to a
subsequence gives the necessary lower bounds on the displacement. At the stated
scales the constructions give uniform lower bounds for the pivots.
\end{proof}

There is also a quantitative necessity for growing $m$. Under the comparable-product
hypotheses of Theorem~\ref{bounds}, suppose all the $L^4(\sigma)$ norms in one order
are at least $\kappa k^{1/8}$ for fixed $\kappa>0$. Lemma~\ref{tube} forces
$\omega(X)\ge\varepsilon(\kappa)>0$ for large $N$, since a sequence with
$\omega(X)\to0$ would contradict the norm bound. Hence \eqref{necessary} applies
with a constant depending on $\kappa$.

\subsection{Orientation on a fixed set of geodesics}\label{sec:par}
\begin{theorem}[Parity of antipodal reversals]\label{parity}
Let $Z$ be quasi-uniform with comparable products. Suppose additionally that $Z\cup(-Z)$ has $2N$
points separated by $c_2\delta$. Replace a fixed number $m$ of different poles $h$ by $-h$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $m$ is odd, $\beta_+(X)\asymp1$ for every such choice.
\item If $m=2$, let $\epsilon=d(h_1,-h_2)$. Then
\[
 \beta_+(X)\asymp \min\{1,(1+\epsilon/\delta)/\sqrt{\log N}\}.
\]
\item For every fixed positive even $m$, choices with $\beta_+(X)\asymp1$ and choices with
$\beta_+(X)\asymp(\log N)^{-1/2}$ both exist.
\end{enumerate}
For $N=2k+1$ with no reversal, every ordering satisfies \eqref{loss}. With one reversal, placing the
reversed pole last also forces the loss at that last step, independently of the preceding order.
\end{theorem}

All the orientations above have the same projective Riesz energy
$\sum_{i\ne j}(1-\langle x_i,x_j\rangle^2)^{-s/2}$ for every $s>0$, as in Cl\'ement and Steinerberger
\cite[Section 2.1]{CS}. Thus even the entire family of these energies cannot decide whether a
successful ordering exists for the chosen orientations.

\begin{proof}[Proof of Theorem~\ref{parity}]
In this case $A=-H$. The separation hypothesis ensures all new lists are separated. On spinors put
$J(z,w)=(-\bar w,\bar z)$, so $J^2=-I$ and $J$ covers the antipodal map. In \eqref{rational} choose
$s_{-h}=Js_h$. Directly from the determinant,
\[
 \ell_{-h}(Js)=\overline{\ell_h(s)},\qquad
 \ell_h(Js)=-\overline{\ell_{-h}(s)},\qquad
 \rf(Js)=\frac{(-1)^m}{\overline{\rf(s)}}.
\]
Let $u$ be at fixed positive distance from $H\cup(-H)$, as in Lemma~\ref{partial}. The same holds for
$-u$. If $m$ is odd, both \eqref{rational} and \eqref{coeffs} apply to give
\[
 2\le |\rf(u)|+|\rf(u)|^{-1}
   =|\rf(u)-\rf(-u)|\lesssim\delta T .
\]
Thus $T\gtrsim\delta^{-1}$ and Theorem~\ref{finite} applies.

For two reversals, pair $h_1$ with $-h_2$ and $h_2$ with $-h_1$. When $\epsilon\le1/2$, the two
deleted poles are at distance $\sqrt{1-\epsilon^2}\ge\sqrt3/2$. At each $y$ at least one denominator
corresponds to a pole at distance bounded below. The corresponding ratio is $O(1)$ and the other is at
most $1+\epsilon/\delta$. Evaluating at $h_1$ gives the converse up to constant factors. For
$\epsilon>1/2$, the value at $h_1$ is at least $c/\delta$, so the truncated formula holds in both
ranges.

For fixed even $m$ choose $m/2$ distinct, mutually nonantipodal reference directions and take nodes
within $O(\delta)$ of those directions and their opposites by covering. In each pair the two new nodes
can be matched to the two old ones within $O(\delta)$. Hence $T=O(1)$. For the other outcome, choose
all $m$ nodes near fixed distinct directions inside one small cap. At any deleted pole the numerator
of $W$ is bounded below and the denominator is $O(\delta)$, giving $T\gtrsim\delta^{-1}$.

Finally, $m=0$ gives $T=1$ and \eqref{loss}. In the one-reversal family, if $-h$ is placed last, its
predecessors are exactly $Z\setminus\{h\}$. Their orthogonal complement is the same line as for the
unmodified final pole $h$, so the normalized vector differs only in phase.
\end{proof}

\subsection{Existence for every large odd cardinality}\label{sec:exist}
We use the latitude construction of Beltr\'an, Etayo, Marzo and Ortega-Cerd\`a \cite[Theorem 1.9,
Remark 1.10 and Section 4 in the arXiv version]{BEMO}. Write $M=\lfloor\sqrt N\rfloor$, $r_j=j$ for
$j<M$, $r_M=N-M(M-1)$ and $r_{2M-j}=r_j$. Then $j\le r_j\le3j$ for $j\le M$ and $\sum_j r_j=N$. With
$s_j=\lfloor r_j/6\rfloor$ and $s_1=s_{2M-1}=0$, the central polygon of each band has $r_j-2s_j$
vertices and an intervening boundary polygon has $s_j+s_{j+1}$. Empty polygons are omitted. The
construction permits independent rotations of these regular polygons. It gives separation and covering
at scale $\delta$ and, after scaling the product by a common factor, modulus comparable to
$d(y,Z)/\delta$. Taking the derivative at each zero gives comparable products $D_x$.

For each pair of opposite nonzero latitudes, put the lower polygon half a step from the antipodes of
the upper polygon. On the equator the central count $r_M-2s_M$ is odd, since $N$ is odd, so it already
interlaces with its antipodes. The angular spacings between distinct occupied latitudes are bounded
below by a constant times $\delta$ by the band geometry in \cite[Section 4.1]{BEMO}. A half step on
any polygon with at least two vertices gives at least half the chordal spacing of its neighbors. For a
singleton, its distance to the polar axis is bounded below by a constant times $\delta$, since the
extreme band centers have heights $\pm(1-r_1/N)$. This proves the required separation for the doubled
set. The choices in the parity theorem therefore apply along every sufficiently large odd $N$.

\subsection{Loss for forward pivoting after one move}
A small last pivot only bounds the overlap with its own kernel. For one replacement we can pass from
this single overlap to a bound uniform over all beams. We use the notation and initial hypotheses of
Section~\ref{sec:pivots}.

\begin{theorem}[Uniform control of the last overlap]\label{alg:one}
Replace a single $h\in Z$ by $a$ and assume final separation at least $c_1\delta$ with fixed $c_1>0$.
For any order with last node $x$ and last residual $p_N=d_X(x)$,
\begin{equation}\label{alg:loss}
 \sup_{y\in S^2}|\langle u_N,q_y\rangle|
 \ \lesssim\ p_N+(\log N)^{-1/2}.
\end{equation}
For $N=2k+1$ and each fixed $2<p<6$ the last normalized output of every maximum-residual forward order
satisfies $\|\Phi_k u_N\|_{L^p(\sigma)}=o(k^{1/4-1/(2p)})$. The corresponding normalized ratio for RP tends to zero in
probability.
\end{theorem}
\begin{proof}
Write $\Delta_z(y)=\delta+d(y,z)$, $W(y)=\Delta_a(y)/\Delta_h(y)$ and $P_{X,x}$ for the product of
linear factors at all final nodes other than $x$. By Lemmas~\ref{integral} and~\ref{transfer}, with
$D$ the original product scale and $I=N\|P_{X,x}\|_{L^2(\sigma)}^2$,
\begin{align}
 D_x(X)&\asymp D W(x),&
 |P_{X,x}(y)|&\lesssim D\,\frac{\delta\Delta_a(y)}{\Delta_h(y)\Delta_x(y)},\label{alg:upper}\\
 I&\asymp D^2\int\frac{\Delta_a(y)^2}{\Delta_h(y)^2\Delta_x(y)^2}\,d\sigma(y).\label{alg:lower}
\end{align}
In \eqref{alg:upper}, $\Delta_a(y)\le\Delta_x(y)+d(x,a)$ and
$\Delta_h(y)\Delta_x(y)\ge\delta\Delta_h(x)$, by expanding the product. Consequently the supremum is
at most $CD(1+W(x))$.

For a uniform lower bound in \eqref{alg:lower}, let $w$ be the farther of $h,x$ from $a$, set
$t=d(w,a)$, and call the other point $w'$. Then $d(w,w')\le2t$. At radius $r=d(w,y)$ outside
$[t/2,2t]$, the triangle inequality gives $\Delta_a(y)\gtrsim\delta+r+t$ and
$\Delta_{w'}(y)\lesssim\delta+r+t$. Therefore
\[
 I\gtrsim D^2\int_{[\delta,1]\setminus[t/2,2t]}
                      \frac{2r}{(\delta+r)^2}\,dr
 \gtrsim D^2\log N .
\]
Deleting an interval of bounded ratio costs only a bounded amount. The same proof covers $t=0$. The
exact final transform has modulus $|P_{X,x}(y)|/\sqrt I$, and $p_N=D_x(X)/\sqrt I$. These identities
give \eqref{alg:loss}. Apply Theorem~\ref{alg:forward} and Lemma~\ref{tube}. For RP the deterministic
implication holds uniformly on the high-probability event by the subsequence criterion.
\end{proof}

For $a=-h$ on the arrays of Section~\ref{sec:exist}, Theorem~\ref{parity} and Proposition~\ref{greedy}
give uniformly positive backward pivots. The forward loss holds even if the reversed site is chosen
first, a permissible tie choice since all the initial diagonal entries equal one.

\subsection{Symmetric orthogonalization}\label{sec:symmetric}
Dropping the requirement on prefix spans allows the use of L\"owdin's symmetric orthogonalization
\cite{Lowdin}. The polar factor \cite{Higham} controls all the diagonal overlaps using only an upper
bound on the Gram norm.

\begin{lemma}\label{polar}
Let $Q$ have $s$ unit columns in a real or complex Hilbert space of dimension at least $s$ and
$G=Q^*Q\le C I$. There is an isometry $U$ on the coefficient space into the ambient space for which
\[
 Q=U\sqrt G,\qquad
 |\langle Ue_j,Qe_j\rangle|=(\sqrt G)_{jj}\ge C^{-1/2}.
\]
\end{lemma}
\begin{proof}
The dimension hypothesis lets us extend the polar partial isometry on $(\ker Q)^\perp$ to an isometry
$U$. For independent columns $U=QG^{-1/2}$. Now $\sqrt G\ge G/\sqrt C$ by functional calculus and
$G_{jj}=1$.
\end{proof}

\begin{proposition}[Symmetric orthogonalization]\label{prop:symmetric}
For any $N$ distinct poles separated at scale $\delta$ on $\ssq$, the columns of $Q_XG_X^{-1/2}$ have
uniformly positive absolute overlaps with their respective kernels. For $N=2k+1$
their images under $\Phi_k$ satisfy the bounds in \eqref{sat}.
\end{proposition}
\begin{proof}
Interpolation gives independence, while separation yields \eqref{eq:bessel}. Apply Lemma~\ref{polar} and
then, for odd $N$, \eqref{duality}.
\end{proof}
For odd $N$ and quasi-uniform arrays with comparable products, the harmonic basis satisfies \eqref{sat} even
though every triangular order satisfies \eqref{loss} by Theorem~\ref{general} and Section~\ref{sec:transfer}.

\end{document}